\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,graphicx,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The price of a late query},
pdfsubject={Conditional means, query timing and categorical sampling}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Unif}{\operatorname{Unif}}

\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries The price of a late query\par}
\vspace{.45em}
{\large Unbiased Bellman gradients from one draw and a fair bit\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ab}{\mathcal A}
\newcommand{\Ex}{\mathcal E}
\newcommand{\K}{\mathcal K}
\newcommand{\X}{\mathcal X}
\newcommand{\indp}{\mathbf 1}
\begin{abstract}
A simulator returns one categorical outcome. Can its random draw also estimate a conditional mean, so that multiplying by any function of the outcome gives an unbiased product of expectations? We give an exact price for specifying the query after logging. With inverse sampling in one interval per category, an early query costs worst variance one with a fair bit, or one third with the uniform seed. Both late variances increase by a factor asymptotic to $3k/8$ for $k$ categories. For arbitrary categorical samplers revealing their entire seed we determine the exact late optimum. It is $k/12+\sqrt{k-1}/6+O(1/k)$ and matches the one-interval value precisely for $k=2,4,5,6$. For a batch of hidden teachers the minimax error of a preassigned design is characterized at every sample size by an approximate factorization norm of the query menu. A corresponding adaptive converse matches at large sample sizes. We test residual learning on frozen transformer probabilities and a continuous off-policy example. A seed-derived bit removes cloning bias. With the logits available, drawing twice was competitive in time and more accurate than the fair bit.
\end{abstract}

\section{The timing of a statistical question}
Suppose a system will release one draw $Y$ from a probability vector $p$, and a downstream learner wants to estimate
\begin{equation}\label{eq:product}
        \Big(\sum_i p_i f_i\Big)\Big(\sum_i p_i g_i\Big)
\end{equation}
for scalar $f_i$ and possibly vector-valued $g_i$. Multiplying $f_Yg_Y$ instead introduces a covariance. Drawing twice from the same $p$ resolves this issue, if the second draw is available. In some systems a hidden state is used just once and a fresh request draws a different state.

We study an intermediate interface. The simulator can place the categories in a requested order and can log part of the random number used by inverse sampling. The returned token keeps its exact law. Neither the learner nor the bit encoder is given the probabilities. A comparison of each candidate's value to a common random threshold at the simulator is sufficient. The learner needs only the selected value and a single extra bit to estimate the first factor in~\eqref{eq:product}, even after conditioning on $Y$.

The crucial distinction is when the vector $f$ becomes available. We give exact worst-case variances, a family of optimal decoders, and a lower bound that does not require conditionally unbiased decoding. The latter makes the distinction relevant to batch learning, where biases may be handled across records.

\smallhead{The learning question.}
For a squared Bellman residual, the two factors are the residual and its derivative. A single sampled successor ordinarily makes those quantities dependent. The bit corrects the scalar factor while keeping the sampled successor for the derivative. The price is control of the simulator and a known partition of possible successors. Section~\ref{sec:residual} tests a case in which one existing model pass supplies that partition, then a continuous example in which temporal-difference learning diverges. We retain a repeated-state control in Appendix~\ref{app:tabular} because counting is a strong alternative when the same source recurs.

\section{Observation model and results}
Let $k\ge2$. The unknown $p$ is any probability vector on $[k]=\{1,\ldots,k\}$. A public design $D$ independent of $p$ specifies an order of the labels. Allow arbitrary independent design coins. Given a fresh $U\sim\Unif[0,1)$ independent of $D$, partition $[0,1)$ in this order with one interval of length $p_i$ per label. Observe the owner $Y$ of $U$. In the full experiment also observe $D,U$. In the bit experiment observe $D,H$ where $H\in\{0,1\}$ is generated from $D,U$ and independent private randomness only. It is fair given $D$. Its rule may depend on the query if known to the designer. It has no access to the label, interval endpoints or probabilities.

The query $f\in[0,1]^k$ is either \emph{early}, available to the designer before sampling, or \emph{late}, available only to the decoder. In both cases the decoder can use it. Write $m_p=p^\top f$. A scalar estimate $W$ must satisfy
\begin{equation}\label{eq:condition}
       \E_p[W\mid Y=i]=m_p \qquad (p_i>0)
\end{equation}
for every $p,f$. This is equivalent to unbiased estimation of~\eqref{eq:product} by $Wg_Y$ for every $g$, by taking indicator functions. We minimize $\sup_{p,f}\Var_p(W)$ over designs and decoders satisfying~\eqref{eq:condition}. This variance averages over $Y$ and all randomness. In the late case one common design must work for every fixed query. We do not allow a query selected as a function of the observed record.

\begin{theorem}[Exact timing penalty]\label{th:price}
Define
\[
 C_k=\frac{3}{2(k+1)}\left\lfloor\frac{(k+1)^2}{4}\right\rfloor.
\]
The optimal worst-case variances for one-interval inverse sampling are
\begin{center}
\begin{tabular}{lcc}\toprule
Query is known & One fair bit & Exact uniform \\\midrule
Before sampling & $1$ & $1/3$\\
After logging & $C_k$ & $C_k/3$\\\bottomrule
\end{tabular}
\end{center}
All four upper bounds are attained. With $k=2$ timing makes no difference. For general $k$, both penalties are asymptotic to $3k/8$.
\end{theorem}

We also consider a general sampler. A public seed $\omega$ is independent of $p$. A measurable function of $p,\omega$ returns a single label of law $p$. Give the decoder all of $\omega$. This includes independent coins for design and sampling and allows disconnected regions for a given label. No other quantity depending on $p$ is released.

\begin{theorem}[Arbitrary samplers]\label{th:general}
With the whole independent seed, the early optimum is $1/3$. The late optimum is $R_2=1/3$ and, writing $m=k-1$, for $k\ge3$ it is
\begin{equation*}\label{eq:global}\tag{V1}
 R_k=\min_{z>0}\max_{a\in\{0,\ldots,m\}}
 \frac{z+1}{3z}\,a\left(1-\frac{a}{m+z}\right)
 =\frac{k}{12}+\frac{\sqrt{k-1}}6+O(k^{-1}).
\end{equation*}
Equality with $C_k/3$ holds exactly at $k=2,4,5,6$.

\end{theorem}

 The values for $k=3,4,5,6,7$ are $4/9,3/5,3/4,6/7$ and approximately $.987004$. In particular the three-label interval value $1/2$ is already strictly suboptimal.

For a batch experiment draw an unobserved $P$ afresh from an unknown law $\mu$ on the simplex on each of $n$ records. Put $M=\E_\mu PP^\top$. The target for query $f$ is $Mf$, the vector version of~\eqref{eq:product} with $g_i=e_i$ averaged over $\mu$. This is also the gradient of $\tfrac12\E_\mu(P^\top f)^2$ with respect to $f$. Draws need not share the same probabilities. The sampler knows the current $P$ and generates a label of this law. It has no private memory of earlier latent vectors. The learner may choose the next design based on past public observations.

\begin{theorem}[Menus of questions]\label{th:menu}
Let a list of $m\ge1$ possible queries in $[0,1]^k$ be known before the experiment, with the requested index specified only afterward. Minimize worst-case expected squared Euclidean error for $Mf$ over all estimators, allowing bias. The worst case ranges over menus, populations, and fixed requested indices. Write $d=\min(k,m)$. Let $R_{\rm pre}$ denote worst-menu risk when all designs are preassigned and $R_{\rm ad}$ the corresponding risk allowing adaptive designs. At every $n\ge1$, with absolute constants,
\[
 R_{\rm pre}\asymp\min(d/n,n^{-1/2}),\qquad
 c\min(d/n,n^{-2/3})\le R_{\rm ad}\le R_{\rm pre}.
\]
In particular $R_{\rm ad}=\Theta(d/n)$ at $n\ge d^3$. The preassigned upper bound uses a single fair bit in addition to a label and public settings. The lower bound allows any general sampler with a fully visible seed. If the requested index is specified before sampling the risk is $\Theta(1/n)$ for all $n$.
\end{theorem}

This concerns an unknown fixed index in a known menu. It does not control the expectation of the maximum realized error over queries. Section~\ref{sec:menu} gives a result for each compact menu. The remaining small-sample gap concerns adaptive designs.

\section{Early queries need only one comparison per category}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\node[anchor=west] at (0,1.72) {$f=(.8,.2,.6,.1),\quad T=.4,\quad p=(.35,.2,.3,.15)$};
\foreach \x/\y/\i/\col in {0/2/2/pine,2/3.5/4/pine,3.5/7/1/navy,7/10/3/navy}{
\draw[fill=\col!10,draw=\col] (\x,0) rectangle (\y,.7);
\node[\col] at ({(\x+\y)/2},.35) {$\i$};}
\draw[thick,clay,->] (5.8,1.14)--(5.8,.68);\node[clay,anchor=west] at (5.9,1.02) {$U=.58$};
\node[pine] at (1.75,-.3) {$f_j\le T$};
\node[navy] at (6.75,-.3) {$f_j>T$};
\node at (5,-.98) {$Y=1\qquad V=.32\quad\Longrightarrow\quad B=+1\qquad W=.8-1=-.2$};
\end{tikzpicture}
\caption{A threshold partitions the outcomes, with one realized tie order shown. Only the sampled label and the comparison bit are needed to reconstruct $W$. The decoder uses no permutation memory. A valid estimate may lie outside the range of the query.}
\end{figure}
Draw a threshold $T$ uniformly on $[0,1]$. Put labels with $f_j\le T$ first and the others last. Break ties within each of the two blocks using a fixed list or its reversal, chosen by a fair coin independent of $T$. Let $s_{ij}=1$ when $j$ precedes $i$ and $-1$ when it follows, with $s_{ii}=0$. Then
\[
 \E s_{ij}=f_i-f_j.
\]
When the threshold lies between the values, the sign follows their order. In the remaining cases the two orders cancel. This does not require an independent uniform permutation.

For the bit take $H=\ind_{\{V<U\}}$ with an independent private uniform $V$. Set $B=2U-1$ for full observation or $B=2H-1$ for the bit. Conditional on the design and winner, $U$ is uniform in the selected interval and
\begin{equation}\label{eq:sign}
 \E[B\mid D,Y=i]=\sum_j s_{ij}p_j.
\end{equation}
The order remains distributed according to its design law given $Y=i$, since every order has winning probability $p_i$. Thus the simple estimate
\[
                   \boxed{\,W=f_Y-B\,}
\]
satisfies~\eqref{eq:condition}. No record of the order is needed by this decoder.

For any estimate satisfying~\eqref{eq:condition} we have
\begin{equation}\label{eq:variance}
  \Var_p W=\E_p(W-f_Y)^2-\Var_p f_Y.
\end{equation}
Indeed $\Cov(W,f_Y)=0$. Therefore the variance is $1/3-\Var_p f_Y$ with $U$ and $1-\Var_p f_Y$ with $H$. For a query with range $L=\max_j f_j-\min_j f_j>0$, use a threshold uniform over this range and return $f_Y-LB$. This gives the corresponding constants multiplied by $L^2$ before subtracting the variance of $f_Y$. A constant query needs no correction. For arbitrary $g$, the second moment of $Wg_Y$ also depends on $g$ and on how $W^2$ covaries with the sampled label. We make no assertion that these rules minimize every product variance.

\section{Why those early constants are necessary}\label{sec:early}
A decoder can be taken deterministic given its observations by conditional averaging. Fix two distinct labels $i,j$ with $f_i=0$, $f_j=1$ and consider $p=xe_i+(1-x)e_j$. On one common independent tape $\omega$ let $A_x=\{Y=i\}$ for this input and let $W_i$ be the decoder output on a report of $i$. The same tape can be used for the continuum of inputs because the sampling function is jointly measurable. The quantities
\begin{equation}\label{eq:binary}
  \Pp(A_x)=x,\qquad \E[\ind_{A_x}W_i]=x(1-x),\qquad \E W_i=0
\end{equation}
follow from the requirements, using the pure input $e_i$ for the last equation. Define
\begin{equation}\label{eq:htest}
   h=6\int_0^1(\ind_{A_x}-x)\,dx.
\end{equation}
Then $\E hW_i=1$ and
\[
 \E h^2\le36\int_0^1\int_0^1(\min(x,y)-xy)\,dx\,dy=3.
\]
Hence at $p=e_i$, $\Var W_i\ge1/3$ for every general sampler. Finite variance can be assumed, and no nesting of the events is needed.

\smallhead{Conditional fairness.}
For a bit let $r(D)=\Pp(H=1\mid D)$. Relabel the two bit values at each design, for the fixed decoder at $i$, so that $W_i=a(D)+b(D)(H-r(D))$ with $b\ge0$. Recall $\Pp(A_x\mid D)=x$. By the maximal intersection bound and $\E a=0$,
\begin{equation}\label{eq:bridge}
 x(1-x)\le\E[b(D)K(x,r(D))],\qquad K(x,r)=\min(x,r)-xr .
\end{equation}
For $r=1/2$, $K\le x/2$, so $\E b\ge2$ by taking $x\downarrow0$. Thus $\Var W_i\ge \E b^2/4\ge1$.

\smallhead{Fair only on average.}
The bit convention has a measurable cost. If we require only $\Pp(H=1)=1/2$, the early optimum with independent public settings is $\pi^2/16$. Indeed integrate~\eqref{eq:bridge} against $[4(x(1-x))^{3/2}]^{-1}dx$. The left side integrates to $\pi/4$. Splitting the kernel integral at $x=r$ gives $\sqrt{r(1-r)}$. By Tonelli and Cauchy--Schwarz, $\E[b^2 r(1-r)]\ge\pi^2/16$, even without a marginal fairness requirement.

For attainment apply the established scalar compression construction discussed in~\cite{jiang,ben}. Independently of the early order and $U$, draw a public $R$ with density $g(r)=(8/\pi)\sqrt{r(1-r)}$ and use $H=\ind_{\{U\ge R\}}$. The bit is fair marginally. The score $B=2(H-(1-R))/g(R)$ has conditional mean $2U-1$ given $U$ and second moment $4\int_0^1 r(1-r)/g(r)\,dr=\pi^2/16$. Hence $f_Y-B$ attains the bound. The design now includes $R$, so the bit is not fair conditional on it. We return to conditional fairness from here on.

\section{Optimal decoders when the query comes later}\label{sec:late}
Use one uniform random order. For each $i$, vectors below run over $j\ne i$. Write $S_i=(s_{ij})$, $d_i=(f_j-f_i)$ and
\begin{equation}\label{eq:gram}
 G=\E S_i S_i^\top=\tfrac13(2I+\mathbf1\mathbf1^\top),\qquad
 G^{-1}=\tfrac32(I-\mathbf1\mathbf1^\top/(k+1)).
\end{equation}
For two different coordinates the signs disagree just when $i$ is in the middle of the triple, of probability $1/3$. Set
\[
 L_i=d_i^\top G^{-1} S_i,\qquad A_i=d_i^\top G^{-1}d_i,\qquad W=f_Y+L_Y B,
\]
with $B$ as in~\eqref{eq:sign}. That equation gives $\E[L_iB\mid Y=i]=d_i^\top p_{-i}$, proving~\eqref{eq:condition}. Since $A_i$ is convex in $f$, its maximum is attained at a binary query. When $a$ labels have the value opposite to $i$,
\begin{equation}\label{eq:A}
 A_i=\tfrac32 a(1-a/(k+1)).
\end{equation}
The maximum over $a=0,\ldots,k-1$ is $C_k$. With the bit, $B^2=1$ and the correction's second moment equals $\sum_i p_iA_i\le C_k$. This proves the late bit upper bound by~\eqref{eq:variance}.

\subsection{The exact uniform and the dependent second moment}
\smallhead{Proof idea.} A large signed sum on a row need not coincide with a typical location in its interval. The product of the two outside masses tags precisely those triples for which the row lies in the middle. Conditioning on the middle priority gives a tractable second moment. Its errors cancel only after the three possible centers of each triple have been pooled.

The observed label depends on $U$. In general $L_Y^2$ and $(2U-1)^2$ cannot be averaged separately. We prove directly
\begin{equation}\label{eq:upperu}
 \E L_Y^2(2U-1)^2\le C_k/3.
\end{equation}
The left side is convex in $f$, so take $f$ binary. For each $i$ let $\ell_i,r_i$ denote mass strictly before and after $i$. Integration of the squared score over its interval gives
\[
 p_i[(\ell_i-r_i)^2+p_i^2/3]=p_i[g(p_i)-4\ell_i r_i],\qquad
 g(x)=1-2x+4x^2/3 .
\]
Fix three distinct labels $i,j,l$. Let $D_i$ denote $\E[L_i^2\mid i\text{ between }j,l]$ for this triple. We claim
\begin{equation}\label{eq:triple}
                  D_i+D_j+D_l\ge A_i+A_j+A_l .
\end{equation}
For a derivation put $K=k+1$, $t=a/K$, and $c_h=\tfrac32(\ind_{\{f_h\ne f_i\}}-t)$ for all $h\ne i$, where $a$ is the opposite count for $i$. These are the coefficients of $L_i$ up to a global sign. Represent the order by iid continuous uniform priorities. Conditional on the middle event, the priority $u$ of $i$ has density $6u(1-u)$, and the two orders of $j,l$ around $i$ are equiprobable. The remaining signs are conditionally independent given $u$ with mean $2u-1$. Because $\E(2u-1)^2=1/5$ under this density,
\[
 D_i=(c_j-c_l)^2+\tfrac45\sum_h' c_h^2
                   +\tfrac15\left(\sum_h' c_h\right)^2,
\]
where primed sums exclude all three indices. Inserting $\sum_{h\ne i}c_h=3t$ and $\sum_{h\ne i}c_h^2=\tfrac94[a(1-t)^2+(k-1-a)t^2]$ and using~\eqref{eq:A} gives
\[
 A_i-D_i=\tfrac3{10}\left(b_i-Kt(1-t)\right),
 \quad b_i=0,-3,6
\]
when respectively zero, one, or two of $j,l$ are opposite to $i$. The $b$ values sum to zero on a constant triple and also on a mixed triple, proving~\eqref{eq:triple}.
 
Expand $\ell_i r_i$ over unordered pairs separated by $i$. Every such middle event has probability $1/3$. Group the three terms with the same mass product $p_i p_j p_l$ and use~\eqref{eq:triple}. The correction second moment is at most
\[
 \sum_i p_i A_i\left[g(p_i)-\frac43\sum_{j<l,\ j,l\ne i}p_jp_l\right]
 =\frac13\sum_i p_i A_i\left[1-2p_i+2\sum_jp_j^2\right].
\]
The factors multiplying $A_i$ are nonnegative since $1-2p_i+2p_i^2>0$, and they sum to $1/3$. This proves~\eqref{eq:upperu}, including $k=2$ when there are no triples.

\subsection{Matching lower bounds for late queries}
Symmetrize any common sampler over a uniform relabeling of the categories and undo the relabeling at the decoder, permuting the query accordingly. Conditional unbiasedness is preserved. Since the target is the same scalar under relabeling, the worst variance does not increase. The resulting order is uniform, although the decoder may still exploit all additional design information.

Fix $i$ and put $g_i=W_i-f_i$ for the output when the report is $i$. At $p=e_i$, this function of the seed is centered. For each $j\ne i$ define $U'=1-U$ if $s_{ij}=1$ and $U'=U$ otherwise. On the binary face $p_i=x,p_j=1-x$ the event of reporting $i$ is $U'\le x$ up to null boundaries. Thus
\[
 \E[\ind_{\{U'\le x\}}g_i]=x(1-x)(f_j-f_i).
\]
Differentiation of the integral on the left gives $\E[g_i\mid U'=u]=(1-2u)(f_j-f_i)$ almost everywhere. For a full uniform record, multiply by $1-2u$ and integrate. Then $\E[3(2U-1) S_i g_i]=d_i$. The second moment matrix of the test vector is $3G$. Projection in $L^2$ yields $\E g_i^2\ge A_i/3$.

For a fair bit write $g_i=a(D)+b(D)(2H-1)$ and $h_D(u)=\E[2H-1\mid D,U=u]$. Now $\E g_i^2=\E(a^2+b^2)$. Subtract the regression at $1-u$ from that at $u$ and divide by two. For almost every $u$ simultaneously for all $j$,
\[
 (1-2u)d_i=\E_D\left[b(D) S_i\frac{h_D(1-u)-h_D(u)}2\right].
\]
Taking the inner product with any $v$ and applying Cauchy--Schwarz gives $(1-2u)^2(v^\top d_i)^2\le\E b^2\,v^\top G v$. Let $u$ tend to zero along the full-measure set and use $v=G^{-1}d_i$. This proves $\E g_i^2\ge A_i$. Choosing a maximizing binary query in each lower bound completes Theorem~\ref{th:price}.

\section{Beyond interval samplers}
\subsection{A single matrix must work for every query}
\smallhead{Proof idea.}
Each binary face of the simplex tests one coordinate of a decoder in $L^2$ of its independent seed. The tests have a common matrix of second moments. The same matrix must handle sparse and dense binary queries. The construction mixes two samplers so that their test vectors have exactly that matrix up to scale. Only the combined decoder has to recover the requested mean.

We now prove Theorem~\ref{th:general}. Section~\ref{sec:early} handled the first assertion. For late queries, fix $i$ and use the same independent tape across all queries and all binary faces containing $i$. Set $m=k-1$ within this section. For each $j\ne i$ construct $h_j$ as in~\eqref{eq:htest} from the face indexed by $i,j$. The binary constraint for $g_i=W_i-f_i$ is now $\E[\ind_{A_x^{(j)}}g_i]=x(1-x)(f_j-f_i)$. Hence
\[
 \E[h g_i]=d_i,\qquad M_0=\E hh^\top,\qquad \operatorname{tr}M_0\le3m.
\]
The matrix is nonsingular because the possible $d_i$ span the space. This construction does not require linearity of $W_i$ in the query. Projection at the pure distribution gives $\E g_i^2\ge d_i^\top M_0^{-1}d_i$.

Set $f_i=0$ and choose the other values independently from fair bits. Then $Q=\E_f d_i d_i^\top=(I+\mathbf1\mathbf1^\top)/4$. By matrix Cauchy--Schwarz the supremum is at least
\begin{equation}\label{eq:general-lower}
 \operatorname{tr}(Q M_0^{-1})
 \ge\frac{(\operatorname{tr}\sqrt Q)^2}{\operatorname{tr}M_0}
 \ge\frac{(m-1+\sqrt{m+1})^2}{12m}
 =\frac{k}{12}+\frac{\sqrt k}{6}+O(1).
\end{equation}

For $m>1$ one can improve the finite lower bound by taking a uniform binary vector of exactly $l$ ones on the other coordinates. The two eigenvalues of $Q$ are $l^2/m$ on constants and $l(m-l)/(m(m-1))$ on contrasts, by symmetry and the trace. The same inequality gives the maximum of
$(l+\sqrt{(m-1)l(m-l)})^2/(3m^2)$ over integer $0\le l\le m$.

At $k=5$, $m=4$ and $l=3$, this gives $(3+3)^2/48=3/4$, already matching the interval value. To get every alphabet size, keep the common matrix instead of its trace.

Symmetrize the given sampler by a uniform random relabeling and undo the relabeling on the output and query. Its worst variance cannot increase because the mean at fixed \(p,f\) is unchanged under every relabeling. For clarity, after symmetrization the edge witnesses for \(i,j\) are \[
 h_{ij}=6\int_0^1(\mathbf1\{Y(xe_i+(1-x)e_j)=i\}-x)\,dx.
\] All inputs use the same independent random seed. On binary faces conditional unbiasedness and the pure input give for \(g_i=W_i-f_i\) \[
 E g_i=0,\qquad E h_{ij}g_i=f_j-f_i=:d_{ij},
 \qquad E h_{ij}^2\le3.
\] The last bound uses the joint probability at most \(\min(x,y)\) for membership at the two points as in Section 4. The second moment matrix of \(h_i\) is exchangeable and positive definite, because its possible inner products with \(g_i\) span all coordinates. Increase its common diagonal to 3, weakening the projection bound. For \(m\ge2\) it becomes \(3G\) with \(G=(1-t)I+t\mathbf1\mathbf1^\top\) and \(-1/(m-1)<t<1\). Therefore \[
 E g_i^2\ge \tfrac13 d_i^\top G^{-1}d_i .
\] This is the variance at the pure input. The same \(t\) works for \textbf{all} fixed queries, even when the decoder depends nonlinearly on them. For \(f_i=0\) and exactly \(a\) ones elsewhere the bound equals \[
 \frac{a(m-a)}{3m(1-t)}+\frac{a^2}{3m(1+(m-1)t)} .
 \tag{V2}
\] At \(t\le0\) the term \(a=m\) is at least \(m/3\), worse than the one-interval value for \(m\ge3\). For \(t>0\) set \(z=(1-t)/t\). Then (V2) gives the right side of the minimax formula in Theorem 2. This retains information lost by optimizing separately for each fixed count.
\subsection{Locating the common optimum}
For this calculation assume $m\ge3$. The special case $m=2$ is handled separately below.
Write \(K=m+z,\ c=(z+1)/z\), and \(R_a=c\,a(1-a/K)/3\). At \(z=2\) the value is the exact one-interval optimum. As a function of \(t\) in (V2), the maximum is strictly convex on the relevant domain because each term for \(a\ge1\) is strictly convex and \(a=0\) is inactive. The endpoints \(t=0,1\) cannot be optimal by the preceding comparison and the contrast term as \(t\to1\). Thus the optimum is unique and interior.

The sign of \(R_a'(z)\) for \(a>0\) is that of \[
 a(K+z^2+z)-K^2.
\] At \(z=2\) and \(m=3,4,5\), the active counts straddle \(K^2/(K+6)\), including equality at \(m=4\), so \(z=2\) is optimal. For \(m\ge6\) every active count at \(z=2\) is at most \((K+1)/2<K^2/(K+6)\), by \(K\ge8\). This gives a strict improvement for increasing \(z\). Strict convexity in \(t\) then gives \(z_*>2\).

At \(z=m\) the unique active count \(m\) has positive derivative. Thus \(2\le z_*<m\). Every maximizing count is a nearest integer to \(K/2\). At the optimum zero is between the one-sided derivatives. Consequently \(K^2/(K+z^2+z)\) lies between the extreme active counts, and \[
 |m-z^2|\le 1+\frac{z^2+z}{K}=2-\frac{m-z^2}{K}.
\] This gives \(-3<m-z^2\le2\), since \(K\ge5\). In particular \(z=\sqrt m+O(1/\sqrt m)\). Maximization over integers loses at most \(c/(12K)\) relative to \(cK/12\), and \[
 cK=m+1+2\sqrt m+(z-\sqrt m)^2/z .
\] This proves the expansion once the upper bound is established. The minimax formula can be evaluated exactly by checking the ties \(K=2a+1\) and the roots of the displayed derivative within their active-count intervals.
\smallhead{Closed form.}
Write \(m=k-1\), and set \(m=1\) aside with \(R_2=1/3\). If \(m=s^2\pm1\) for a positive integer \(s\), then \[
 z_*=s,\qquad R_k=\frac{s+1}{12s}\left(m+s-\frac1{m+s}\right).
\] Otherwise set \(a\) to the nearest integer to \((m+\sqrt m)/2\). Then \[
 z_*=\frac m{\sqrt{(m-1)a/(m-a)}-1},\qquad
 R_k=\frac{(a+\sqrt{(m-1)a(m-a)})^2}{3m^2}.
\] The first case includes \(k=3\) by the separate construction. This classification shows exactly when the best fixed-count lower bound is strict.

To verify it, the strict convexity in \(t=1/(1+z)\) is sufficient because every positive count in (V2) has a strictly convex constant-direction contribution. With \(K=m+z\), a tie requires \(K\) odd integral, hence \(z\) integral and \(m-z^2\) odd. The necessary optimizer interval \(-3<m-z^2\le2\) above follows by writing the stationary target as \(K^2/(K+z^2+z)\) and using distance at most \(1/2\) to \(K/2\). Thus ties at the optimizer require \(m-z^2=\pm1\). Conversely either sign at \(s=z\) puts the stationary target strictly between the two active counts since \(|m-z^2|<2-(m-z^2)/K\). Both active terms then have nonzero derivatives of opposite sign. Each of the active counts has a strictly smaller individual minimum, and every inactive count is already strictly below the optimum at this same point. If neither sign occurs, there is no tie anywhere on the segment from \(\sqrt m\) to \(z_*\), because the same necessary interval holds on that segment. The unique active count is the specified \(a\). It lies strictly between 1 and \(m\) for \(m\ge4\). Setting its derivative to zero gives the second formula. At \(m=2\) the tie argument is immediate from the two counts in the three-label calculation below.
Writing \(\rho=\operatorname{dist}((m+\sqrt m)/2,\mathbb Z)\), a more precise expansion is \[
 R_k=\frac{k}{12}+\frac{\sqrt m}{6}-\frac{\rho^2}{3m}
       +O(m^{-3/2}).
\] Indeed the continuous maximum at the optimizer differs from the one at \(\sqrt m\) by \((z_*-\sqrt m)^2/(12z_*)=O(m^{-3/2})\). Its integer loss is \(c\,\operatorname{dist}(K/2,\mathbb Z)^2/(3K)\), and the distance is 1-Lipschitz. At \(m=s^2\) the loss is zero. Along \(m=s^2+1\) the rescaled loss tends to \(1/12\).

\subsection{A tournament on independent edges}
We construct a query-independent sampler on the entire simplex. Its public tape supplies independent uniforms $V_{ij}$ on $[-1,1]$ for unordered pairs with one orientation fixed, using $V_{ji}=-V_{ij}$. Put the labels on leaves of a fixed binary tree. The sampler has access to $p$ and the decoder does not.

At a node with positive child masses $a,b$, let $i,j$ be the child winners. Put $s=a+b$ and $x=a/s$. With probability $s$ give the match to $i$ if $V_{ij}\ge1-2x$, else to $j$. With the remaining probability choose $i$ with probability $x$ independently of that pair variable. All additional coins are independent by node and independent of the edge uniforms. A zero-mass child loses to a positive one, and a subtree of mass zero needs no winner. Each child wins with probability proportional to its mass. The edge between the two child winners cannot have been used earlier, so induction gives $\Pp(Y=i)=p_i$. The test is symmetric under switching children up to null boundaries.

\begin{lemma}\label{lem:tour}
For $p_i>0$ and $j\ne i$, conditional on $Y=i$,
\[
 \E V_{ij}=p_j,\qquad
 \E V_{ij}^2\le1/3+2p_j/3.
\]
The incident edges split into independent groups along the path from $i$ to the root. Distinct edges in the same group have zero mixed second moment under this conditioning.
\end{lemma}
\begin{proof}
The sibling subtrees along the path partition all other labels. Condition on $i$ winning every match on its path. The event is the intersection of independent tests, one for each sibling subtree, evaluated with $i$ fixed as the contestant. Each uses only that subtree's randomness, a disjoint set of incident edges and the coins at that node. Thus the groups stay independent.

At the node containing $j$ in its sibling block of mass $b>0$, the conditional probability that $j$ competes is $p_j/b$, because the chance $x$ of $i$ beating the opponent is constant over the opponent's identity. When $j$ competes and $i$ wins, the edge is uniform on $[1-2x,1]$ with probability $s$, otherwise uniform on $[-1,1]$. The branch probability is unchanged since both tests have the same winning probability. The first interval has mean $1-x$ and second moment $1-2x+4x^2/3$. The unused edge has mean zero and second moment $1/3$. Thus
\[
 \E[V_{ij}\mid Y=i]=(p_j/b)s(1-x)=p_j,\qquad
 \E[V_{ij}^2\mid Y=i]=1/3+(2/3)p_j(1-2x).
\]
Edges to zero-mass opponents are unused. Within each group at most one incident edge competes. Given its identity all other incident edges are independent and centered, giving the claimed mixed moments.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,x=.91cm,y=.83cm]
\foreach \x/\i in {0/1,1/2,2/3,3/4,4/5,5/6,6/7,7/8}
 {\node[draw=navy!60,circle,inner sep=2.2pt] at (\x,0) {$\i$};}
\foreach \x/\y in {0/.5,1/.5,2/2.5,3/2.5,4/4.5,5/4.5,6/6.5,7/6.5}
 \draw[navy!60] (\x,.26)--(\y,1);
\draw[navy!60] (.5,1)--(1.5,2)--(2.5,1) (4.5,1)--(5.5,2)--(6.5,1) (1.5,2)--(3.5,3)--(5.5,2);
\draw[very thick,pine] (0,.26)--(.5,1)--(1.5,2)--(3.5,3);
\foreach \x/\y in {.5/1,1.5/2,3.5/3}{\fill[pine] (\x,\y) circle (2pt);}
\node[anchor=west,pine] at (3.8,3) {winner $1$};
\foreach \x/\y/\lab in {1/.66/A,2.5/1.35/B,5.5/2.36/C}{\node[clay] at (\x,\y) {$\lab$};}
\draw[navy!30] (7.7,-.2)--(7.7,3.25);
\node[anchor=west,navy] at (8,3) {Separate race};
\node[anchor=west] at (8,2.28) {$E_i\sim{\rm Exp}(1)$};
\node[anchor=west] at (8,1.48) {$Y=\arg\min_i E_i/p_i$};
\node[anchor=west] at (8,.68) {score $1-E_Y$};
\end{tikzpicture}
\caption{On the winning path, sibling groups $A=\{2\}$, $B=\{3,4\}$ and $C=\{5,6,7,8\}$ use disjoint edge variables. Independence holds given the tree and winning label. At right is the separate self-mass race of Appendix~\ref{app:finite}. The optimal common decoder mixes the tournament with interval sampling.}
\end{figure}
\subsection{A common decoder for four or more labels}
Take the optimizer \(z\). With public probability \(\lambda=3/(z+1)\) run the uniform permutation one-interval sampler with exact \(U\). On output \(i\) form \(V_{ij}=S_{ij}(2U-1)\), where \(S_{ij}=1\) for \(j\) preceding \(i\) and \(-1\) otherwise. With the remaining probability \(b=1-\lambda\), run the tournament above, using its antisymmetric edge uniforms \(V_{ij}\in[-1,1]\). Relabel the leaves of its fixed binary tree by an independent uniform permutation before each record. Both branches have output law \(p\), even conditionally on their respective permutations. The permutations are part of the seed.

Use a \textbf{single common} decoder, \[
 W=f_i+d_i^\top G^{-1}V_i,\qquad
 G=(1-t)I+t\mathbf1\mathbf1^\top,\quad t=1/(z+1).
 \tag{V3}
\] In the interval branch the conditional mean of \(V_i\) given \(Y=i\) is \((2I+\mathbf1\mathbf1^\top)p_{-i}/3\) by random order signs. In the tournament it is \(p_{-i}\) by the incident-edge calculation in the preceding lemma. The mixture mean is \(Gp_{-i}\), giving the required unbiasedness. Its unconditional seed covariance at the pure input is \(G/3\). Thus (V3) attains all pure-input lower bounds.

Since \(W\) is linear in \(f\) the variance at fixed \(p\) is convex in \(f\). It suffices to bound binary queries. For any observed \(i\) with \(a\) opposite values let \(r=a/K\). Then up to an overall sign the correction coefficients in (V3) are \(c(\mathbf1_{\{f_j\ne f_i\}}-r)\). The variance equals the second moment of the correction minus \(\operatorname{Var}_p f_Y\), by conditional unbiasedness.

Appendix~\ref{app:slack} proves that no mixed input has variance larger than the pure-input maximum. It groups the variance corrections according to the distinct labels of a cubic monomial. Every required inequality reduces to positivity of one of five single-variable quadratics.

\subsection{A sampler for three labels}
The common matrix bound applies for \(m=2\). Counts one and two give, respectively, \[
 1/(3(1-t^2)),\qquad 2/(3(1+t)).
\] The minimum of their maximum over \(-1<t<1\) is \(4/9\) at \(t=1/2\). This is smaller than the one-interval optimum \(1/2\). The preceding mixture cannot use that \(t\), since it would require interval probability \(3/2\). The following different public seed attains the lower bound.

Choose a uniform missing label \(\ell\in\{1,2,3\}\), a fair sign \(\epsilon\), and \(T\sim\mathrm{Unif}[-1/2,1/2]\), independently. Order the two other labels \(i,j\) by a fixed convention. Define the decoder's vector \[
 X_i=T+\epsilon/6,\qquad X_j=-T+\epsilon/6,\qquad X_\ell=-\epsilon/3 .
 \tag{T1}
\] The vector sums to zero. Its distribution is independent of \(p\). Swapping the conventional order only reflects \(T\).

At the sampler compute for every distinct pair \[
 b_{ij}=\frac{1-\sqrt{1-4p_i p_j}}2=b_{ji},\qquad b_{ij}-b_{ij}^2=p_i p_j.
\] The function \(g(v)=(1-\sqrt{1-4v})/2\) on \([0,1/4]\) is convex, increasing and zero at zero. Therefore \(\sum_{j\ne i}b_{ij}\le g(p_i(1-p_i))=\min(p_i,1-p_i)\), by convexity on the interval from zero to the sum. Put \[
 q_i=p_i+\epsilon b_{i\ell},\quad
 q_j=p_j+\epsilon b_{j\ell},\quad
 q_\ell=p_\ell-\epsilon(b_{i\ell}+b_{j\ell}).
\] All are nonnegative and sum to one. Return \(i\) on the top interval of \(T\) of length \(q_i\), \(j\) on the bottom interval of length \(q_j\), and \(\ell\) in the middle. The average probabilities over \(\epsilon\) are \(p\) for each missing label, exactly the required categorical marginal. The probability-dependent lengths are never sent to the decoder.

We claim \[
 E[2X_j\mathbf1_{\{Y=i\}}]=p_i(\mathbf1_{\{j=i\}}-p_j).
 \tag{T2}
\] For distinct \(i,j\) write \(l\) for the third label. Integrating over \(T\) and averaging \(\epsilon\), the three possible missing labels give the following respective contributions before averaging over that uniform label.
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{lr}\toprule
Missing label & Conditional expectation of \(2X_j\mathbf1_{\{Y=i\}}\)\\
\midrule
\(l\) & \(-p_i(1-p_i)+b_{il}^2+b_{il}/3\)\\
\(j\) & \(-2b_{ij}/3\)\\
\(i\) & \(p_i(p_l-p_j)-b_{il}^2+b_{ij}^2-(b_{ij}+b_{il})/3\)\\
\bottomrule\end{tabular}\end{center}
For the first line the integral of \(2T\) over the top interval of length \(q\) is \(q(1-q)\). For the third, take \(j\) as the top label. The integral of \(2T\) over the middle interval equals \(q_i(q_l-q_j)\). Adding the three lines gives \(-2p_i p_j+b_{ij}^2-b_{ij}=-3p_i p_j\). This proves the off-diagonal case, and the diagonal follows by summing over \(j\).

Return \[
 W=f_Y-2\langle f,X\rangle .
\] Equation (T2) gives \(E[W\mid Y=i]=p^\top f\) for every positive-probability label. The covariance of the correction depends only on the seed. For any nonconstant binary \(f\) its square is \(4X_i^2\) for some label \(i\), with \(EX_i^2=(2/3)(1/12+1/36)+(1/3)(1/9)=1/9\). Thus the variance is \(4/9-\operatorname{Var}_p f_Y\) on nonconstant binary queries and zero on constants. By convexity in the query this bounds the full cube, with equality at a pure input. This establishes exact global late variance \(4/9\) at three labels. Together with the pure-input bound and Appendix~\ref{app:slack}, the unrestricted optimum equals the one-interval value exactly at \(k=2,4,5,6\).

The distinction between the two sampler classes matters. Conditional on the \textbf{whole} independent design \((\ell,\epsilon)\) its interval lengths are \(q\), not \(p\). The general experiment requires only that the marginal over the entire independent seed be \(p\).

For $k=2$ the general lower bound in Section~\ref{sec:early} and the two-label interval sampler coincide. This completes the cases of Theorem~\ref{th:general}.

\smallhead{What controls the square-root term?}
The shared correction estimates different directions in different branches. A design assigning the entire self-mass direction to a separate race has to pay for its conditional second moment even when each label has very small mass. Appendix~\ref{app:self} proves a countermonotonicity obstruction, then determines the asymptotic pure-input optimum of this separate score problem. It tends to $3/4$. Substituting that value for a uniform conditional bound would be invalid.

\section{Batch estimation and structured queries}\label{sec:menu}
For the early query average $e_YW$ over records, redrawing the settings independently. Its mean is $Mf$ and its second moment in squared Euclidean norm is at most two. A population on two pure labels and the all-ones query already embeds estimation of a Bernoulli mean. This proves the worst-case early assertion of Theorem~\ref{th:menu}.

\smallhead{How to measure a menu.}
Two query matrices can have the same number of rows, columns and independent directions while their worst errors differ by a factor proportional to the alphabet size. The relevant question is whether all queries have a common inner-product representation with short vectors, up to a uniformly small remainder. We estimate the two parts differently. The lower bounds recover such a representation from any accurate decoder, by testing small changes to the mixing weights of two-label teachers.

Fix \(k\ge2\), \(n\ge1\) and a nonempty compact public menu \(\mathcal F\subset[0,1]^k\) known before the experiment. A fresh hidden \(P\) is drawn independently each record from the same unknown probability law on the simplex. The target for \(f\) is \(Mf=E[PP^\top] f\). One fixed query is announced only \textbf{after} logging. The loss is worst-case \textbf{expected} squared Euclidean error, with the supremum over laws and fixed queries. This does not cover choosing the worst realized query after reading the transcript. The data collection design cannot depend directly on the requested query. Sampling must preserve the law \(\mathrm{Cat}(P)\) on every record, with no private state storing earlier hidden vectors. The preassigned design uses independent-of-teachers scheduling randomness, possibly shared across records. An adaptive policy may use previous public outcomes when choosing the next design. Lower bounds allow general samplers revealing their full independent random seeds. Upper bounds here use only one bit fair conditional on the design, together with the label and public design.

Let \(F\) denote the matrix \(F_{fj}=f_j\) with rows indexed by queries. Write \(\gamma_2(F)\) for the least \(A\) admitting a real Hilbert factorization \(f_j=\langle v_f,w_j\rangle\), \(\|v_f\|\le A,\ \|w_j\|\le1\). One can always project onto the span of the \(k\) label vectors. The entry norm is \(\|F\|_{\max}=\sup_{f,j}|f_j|\). For \(a\ge1\) define \[
 \mathcal G_a(F)^2
   =\inf_{F=G+H}\big\{\gamma_2(G)^2+a\|H\|_{\max}^2\big\}.
 \tag{M1}
\] The summands may be signed. Formula (M1) is a squared approximation tradeoff, allowing any residual tolerance. For finite menus it involves a factorization norm computable by semidefinite optimization. These results are information-theoretic, allowing the menu to be used to choose the design.

\textbf{Structured menu theorem.} Up to universal positive factors, the preassigned minimax risk is \[
 \boxed{\quad R_{\rm pre}(F,n)\asymp
      \frac{\mathcal G_{\min(k,\sqrt n)}(F)^2}{n}.\quad}
 \tag{M2}
\] In particular for \(n\ge k^2\), the rate is \(\gamma_2(F)^2/n\). For adaptive policies one has \[
 \boxed{\quad
 \frac{c}n\sup_{\substack{S\subset[k]\\ |S|\le\min(k,\lfloor n^{1/3}\rfloor)}}
      \gamma_2(F_{\cdot,S})^2
 \ \le\ R_{\rm ad}(F,n)\ \le\ R_{\rm pre}(F,n).
 \quad}\tag{M3}
\] Hence for \(n\ge k^3\) both rates equal \(\Theta(\gamma_2(F)^2/n)\) for \textbf{every} compact menu, up to absolute factors. For menus constant on a fixed partition into \(g\) cells, the same conclusion holds from \(n\ge g^3\) by selecting one representative per cell. For smaller samples the lower and upper bounds for adaptive designs may differ.

The factorization viewpoint has precedents in query workloads, notably Edmonds, Nikolov and Ullman~\cite{fact}. No privacy assumption is made here. The experiment instead constrains a signal-bearing output to have a prescribed categorical marginal even for arbitrary hidden populations.
\subsection{Consequences for Theorem~\ref{th:menu}}
\begin{itemize}
\setlength{\itemsep}{1pt}\setlength{\parskip}{2pt}
\item
  A menu of all block-constant queries on \(g\) groups is the cube \([0,1]^g\) with repeated columns. In general a repeated column does not change either norm in (M1). For \(\gamma_2\) and \(\mathcal G_a\), restriction gives one direction and duplicating the same label vector and residual gives the other. The full grouped cube has \(\gamma_2^2\asymp g\) by a Hadamard submatrix after centering, and hence large-sample risk \(\asymp g/n\). This provides a structural interpretation of the grouped experiment without predicting its optimization trajectory.
\item
  The identity menu \(F=I_k\) has full rank and \(\gamma_2=1\) by the standard basis. Its minimax risk is \(\Theta(1/n)\) for every \(n\). A centered Hadamard menu \(F=(\mathbf1\mathbf1^\top+H)/2\) of the same size can cost \(\Theta(k/n)\) at large \(n\). Indeed \(\gamma_2(H)\ge\|H\|_*/k=\sqrt k\) because the nuclear norm of a product is at most the product of Frobenius norms, and \(\gamma_2(\mathbf1\mathbf1^\top)=1\). This Hadamard menu also has rank \(k\) for the normalized Sylvester convention, since adding the first all-ones column to all columns leaves it invertible. Span dimension alone cannot characterize the risk.
\item
  A finite \(m\)-query menu has \(\gamma_2(F)\le\sqrt{\min(m,k)}\) by the two coordinate factorizations. Taking \(G=0\) or \(H=0\) in (M1) recovers the preassigned upper \(\min(m/n,k/n,n^{-1/2})\). On a Sylvester Hadamard submatrix of order \(d\asymp\min(k,m)\), every approximation with entry error at most \(1/8\) retains factorization cost \(\Omega(\sqrt d)\). To see it, take the Frobenius inner product with the sign Hadamard matrix. It is at least \(3d^2/8\) for the shifted Hadamard after the stated error, while it is at most \(d^{3/2}\gamma_2(G)\) by spectral norm and a factorization. Larger entry error already costs a constant times \(\min(k,\sqrt n)\) in (M1). Thus worst-case preassigned menu risk has exactly the scale in Theorem 3 at every sample size. For (M3) take a Sylvester block of order the largest power of two below or equal to $\min(k,m,\lfloor n^{1/3}\rfloor)$, padding the query list and columns as needed. Its factorization norm squared is at least a constant times this order by the same test. A single active label uses (M5). This gives the adaptive lower bound at every sample size, including $n^{-2/3}$ when $n<\min(k,m)^3$. The general small-sample adaptive upper bound might be improved.
\item
  All claims concern a fixed requested index after the log. Simultaneous empirical guarantees, deployment costs, the optimal adaptive complexity at intermediate menu scales, and a model allowing each record to encode previous latent teachers in private memory are different problems.
\end{itemize}

The proof for arbitrary compact menus is given in Appendix~\ref{app:menu}. In particular the adaptive lower bound uses the same transcript for all queries and requires no unbiasedness of the learner's estimates.

\section{What if the bit can use the probabilities?}\label{sec:larger}
The one-bit restriction in Theorem~\ref{th:price} requires the kernel
$\Pp(H=1\mid D,U,p)=q_D(U)$ to be fixed independently of $p$. Fairness alone does not imply this. Consider a broader late-query experiment. For each public $D$ independent of $p$, let $Y\sim p$ and the bit be fair conditional on $D,p$. Allow any joint coupling of $Y,H$ depending on $D,p$, and reveal just $D,Y,H$. Equivalently the simulator can start with a fair bit and use additional unrevealed coins to choose the label. This changes the optimum.

\begin{proposition}\label{pr:broad}
For $k\ge4$ and $b=k-1$, the optimal late variance under this broader rule is
\[
 \min_{0\le t\le1/3}\ \max_{l=0,\ldots,b}
 \left\{\frac{l(b-l)}{b(1-t)}+
       \frac{l^2}{b(1+(b-1)t)}\right\}.
\]
For instance at $k=10$ the choice $t=1/4$ gives variance at most $4$, strictly below $C_{10}=45/11$.
\end{proposition}
\begin{proof}
As before, symmetrize by an independent random relabeling. Fix $i$ and write the correction on reporting $i$ as $a_i(D)+c_i(D)(2H-1)$. At the pure input $\E a_i=0$ and the variance is at least $\E c_i^2$. At $p_i=x,p_j=1-x$, let $A_j^{(x)}(D)$ be the signed conditional bit mean given $D,Y=i$ for $x>0$. The conditional design law given this label is its original law. Therefore
\[
 \E_D[c_i A^{(x)}]=(1-x)d_i .
\]
The second moment matrix of $A^{(x)}$ is exchangeable and has diagonal bounded by one. Increase its diagonal to one, which can only weaken the projection bound. Write it as $(1-t_x)I+t_x\mathbf1\mathbf1^\top$. It is positive definite for $0<x<1$ by the spanning property. For a binary query with $l$ values opposite to $i$, projection gives a lower bound of $(1-x)^2$ times the expression in braces at $t_x$. This follows by decomposing $d_i$ into the constant and orthogonal subspaces.

For $-1/(b-1)<t<0$ the $l=b$ term already exceeds the maximum at zero. At $t=1/3$ an active maximizing index is $l=\lfloor(b+2)/2\rfloor$ by~\eqref{eq:A}. Its derivative in $t$ is nonnegative there exactly when
$(b-l)(b+2)^2\ge4(b-1)l$. For $b=3$ this is immediate with $l=2$. For $b\ge4$ use $l\le(b+2)/2$ and $(b-2)(b+2)\ge4(b-1)$. By convexity that term cannot decrease for larger $t$. Hence the minimum over the whole permitted range equals the one displayed. Let $x$ decrease to zero. This argument does not impose antisymmetry on the rare-label limits.

For attainment let $D$ generate an antisymmetric matrix $A$ with zero diagonal. With probability $3t$ use the order signs of a uniform permutation, otherwise use independent fair signs above the diagonal. Given $Y=i$, set the signed bit mean to $\sum_j A_{ij}p_j$. This is bounded by one and fairness follows from $p^\top A p=0$. Each row with the diagonal removed, viewed as a column $A_i'$, has second moment matrix $C=(1-t)I+t\mathbf1\mathbf1^\top$. Return $f_i+(2H-1)d_i^\top C^{-1}A_i'$. Its correction has conditional mean $d_i^\top p_{-i}$ and second moment $d_i^\top C^{-1}d_i$. Maximizing this convex form over binary queries gives the formula. For $k=10,t=1/4$ it reduces to $4l/3-l^2/9$ with maximum four.
\end{proof}

\section{Application to a Bellman residual}\label{sec:residual}
Let a source $x$ have a fixed reward $r_x$, categorical transition row $p_x$ and discount $\gamma$. Consider a differentiable bounded value function $v_w$ and the loss
\[
 J_x(w)=\tfrac12(v_w(x)-r_x-\gamma p_x^\top v_w)^2.
\]
Given the current parameters before the next fresh transition, use an early query with $f=v_w$. Then
\begin{equation}\label{eq:gradient}
 (v_w(x)-r_x-\gamma W)
 \big(\nabla_w v_w(x)-\gamma\nabla_w v_w(Y)\big)
\end{equation}
is unbiased for $\nabla_wJ_x(w)$. This follows by conditioning on $Y$ in the first factor. The scalar weight is used as written, without differentiating the stochastic construction. Using $v_w(Y)$ in both factors instead adds $\gamma^2\Cov_{p_x}(v_w(Y),\nabla_w v_w(Y))$ to the expected gradient, with covariance interpreted componentwise.

\smallhead{What the simulator must do.}
The state transition law stays fixed, but the mapping from noise to successor changes. The simulator needs the binary partition of possible outcomes at the current values. Evaluating this partition can cost more than drawing a second sample in ordinary simulators. It could require evaluating a model on all successors. A precise obstruction clarifies the need for this change.

\begin{proposition}[Two limits of one-record decoding]\label{pr:limits}
With just an ordinary draw and independent randomness, no decoder estimates every product in~\eqref{eq:product} unbiasedly. Even revealing the whole seed of a general sampler cannot guarantee a nonnegative $W$ satisfying~\eqref{eq:condition} for every $p,f$.
\end{proposition}
\begin{proof}
At fixed query the first expectation is affine in $p$. Taking $f=g=e_1$ requires $p_1^2$. For the second statement take a query with $f_i=0$ and $f_j=1$. At $p=e_i$ the reported label is $i$ almost surely. A nonnegative estimate of mean zero must vanish almost everywhere on the entire tape when the reported label is $i$. That same function of the tape therefore vanishes on the event $Y=i$ for inputs assigning positive mass to both $i$ and $j$, contradicting the conditional requirement.
\end{proof}

When $|v_w|\le L$, $|r_x|\le R$ and the gradient norm is at most $G$, the early bit gives $|W|\le3L$ by range scaling. The second moment of~\eqref{eq:gradient} is at most $((1+3\gamma)L+R)^2(1+\gamma)^2G^2$. This statement needs the bounds to remain uniform as the number of successors grows. A generic token critic can require evaluating many distinct successor prefixes. We use a critic whose entire successor dependence is a known binary function of the token. The logged event then supports the entire normal equation for this feature map, so its coefficients can be estimated without reusing a record for an adaptively chosen query.

\subsection{A sharp binary comparison}
Write $q$ for the mass of a known set of tokens. Here $H$ denotes the indicator of a hit and $B$ the signed fair bit. Put tokens outside the set first, so
\[
 H=\ind_{\{U>1-q\}},\qquad B=2\ind_{\{V<U\}}-1,\qquad \E HB=q(1-q),
\]
for independent uniforms $U,V$. The original token can be returned by sampling proportionally within the chosen group. We have $\E H=q$ and $\E[H(1-B)]=q^2$. Given $B=+1$, the hit has the law of the maximum of two independent Bernoulli draws of mean $q$. Given $B=-1$ it has the law of their minimum. Thus two draws can simulate $(H,B)$ by a fair choice of which statistic to reveal. This comparison concerns these binary observations only.

\begin{proposition}[One fair bit for a binary square]\label{pr:binary}
Allow any coupling of a Bernoulli hit of mean $q$ and a fair sign, even one chosen as a function of $q$. With no additional public setting, the least worst variance of a fixed unbiased estimator of $q^2$ from $(H,B)$ for $0\le q\le1$ is $1/2$. The preceding coupling attains it with
\[
                         T=H+(1/2-H)B .
\]
\end{proposition}
\begin{proof}
Conditional averaging removes private decoder coins. At $q=0,1$ the two row means must be zero and one, so write $T=H+(a-gH)B$. Unbiasedness gives $g\E HB=q(1-q)$. Since $|\E HB|\le\min(q,1-q)$, taking $q$ down to zero yields $|g|\ge1$. Flip $B$ to make $g>0$. For $c=a/g$ the second moment is
\[
 q+2(c-1)q(1-q)+g^2\E(c-H)^2.
\]
At fixed $c$ this is minimized pointwise by $g=1$, feasible under the displayed coupling. The resulting variance is $c^2+2(1-c)q^2-q^4$. At $q^2=1/2$ it is at least $1/2$ for every $c$ and $c=1/2$ attains this maximum over the interval.
\end{proof}
Minimax variance of the square alone need not optimize the joint estimates of $q$ and $q^2$. In particular replacing $H$ by $H-B/2$ in the first estimate leaves its mean unchanged while changing its covariance with the second.

\subsection{A frozen transformer and a fitted token critic}\label{sec:critic}
Take the 49,152 logits of a frozen SmolLM2-135M pass on WikiText-2 prefixes. A hit means that the next token repeats one of the last 32 tokens. For each prefix let $h_0,\ldots,h_3$ be the four most recent hit indicators, most recent first, each defined relative to its own preceding 32 tokens. Put
\[
 \phi=(1,h_0,h_1,h_2,h_3)^\top,\quad r=h_0,\quad
 a=\phi-.9(1,0,h_0,h_1,h_2)^\top,\quad b=.9(0,1,0,0,0)^\top.
\]
The conditional feature difference is $a-qb$. A linear critic has residual $(a-qb)^\top w-r$. Both possible successor features are known without another transformer evaluation. Prefixes come from text, and the conditional next-token law comes from the frozen model. We fit a one-step conditional objective under this prefix distribution.

For estimates $\widehat q,T$ of $q,q^2$, average
\[
 aa^\top-\widehat q(ab^\top+ba^\top)+Tbb^\top,\qquad (a-\widehat q b)r
\]
over training prefixes, then solve the resulting normal equations. Unbiased coefficients do not imply an unbiased fitted weight vector. A two-draw control uses the mean and product of two independent hits. The symmetric bit arm uses $(H-B/2,H(1-B))$ and the symmetric full-uniform arm replaces $B$ by $2U-1$. A follow-up uses $(H,T)$ from Proposition~\ref{pr:binary}. Cloning uses $(H,H)$. The temporal-difference (TD) equations use $\phi(a-Hb)^\top$ and $\phi r$.

The training and test sets contain 32,768 and 8,192 distinct full prefixes, with no shared prefix. Each block contributes 128 positions, indexed 64 through 191. Adjacent prefixes can be dependent. We held both sets fixed and resampled only the logging randomness in 100 paired replications. We scored mean squared Bellman error (MSBE), the mean squared conditional residual on held-out prefixes using the actual model probabilities. This convention omits the factor $1/2$ in the training objective.
\begin{center}
\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lrrr@{}}\toprule
Training rule & MSBE & MC standard error & Paired gap to two draws\\\midrule
Exact probabilities &.0537089&0&$-.0000053$\\
Two draws from same logits &.0537142&.0000031&0\\
Full uniform, symmetric &.0537168&.0000033&.0000026\\
Fair bit, symmetric &.0537306&.0000074&.0000164\\
Fair bit, minimax square &.0537287&.0000099&.0000145\\
Cloned successor &.0624984&.0000092&.0087842\\
TD equations &.1042825&.0001425&.0505683\\\bottomrule
\end{tabular}
\end{center}
The paired gap of the symmetric fair bit to two draws was $.0000164$ (standard error $.0000079$) at full size and $.0003357$ ($.0001036$) at 1,024 records. A second implementation reconstructed the features from stored token IDs. For 2,100 fits across seven controls, three budgets and 100 replications, direct held-out losses agreed with the archived quadratic evaluation to within $3\cdot10^{-15}$. The additional minimax-square fit uses the same logging draws.

On the archived T4 run, median sampling kernel times at batch size 128 were $1{,}143\,\mu{\rm s}$ for the fair bit, $1{,}119$ for one call drawing twice, $1{,}119$ for exact reduction and one draw, and $1{,}541$ for two separate calls. This comparison reuses the same logits. A second hit also fits in a single extra bit if a service can send an independent probability-aware observation. The fair bit is useful under the restriction to sampler randomness. We found no time advantage over the one-call two-draw control. Neither a many-step rollout nor end-to-end transformer training was required here.

\subsection{What TD divergence can and cannot test}
A deterministic successor removes the covariance in the cloning bias. To isolate this issue, we first reproduced the mean updates on the seven-state example of Baird~\cite{baird,bairdbook}. Use zero rewards, $\gamma=.99$, features $(2e_i+e_8)/\sqrt5$ for $i\le6$ and $(e_7+2e_8)/\sqrt5$ in the last state. The target always chooses the solid action leading to state seven. The behavior uses this action with probability $1/7$ and otherwise transitions uniformly to the first six states. The uniform source law is stationary for behavior. With feature rows $\Phi$ and $D=\Phi-\gamma\mathbf1\Phi_{7,\cdot}$, the expected importance-weighted TD update subtracts $\eta\Phi^\top D w/7$. Its coefficient matrix has a negative eigenvalue $-.0478501$. Starting with every component one except $w_7=10$, after $10{,}000$ deterministic mean steps of size $.01$, the MSBE rose from $13.52$ to $237{,}187$. Residual descent subtracts $\eta D^\top D w/7$ and reached $1.09\cdot10^{-5}$. Here cloning is exactly residual descent. Stochastic target transitions are necessary to exhibit a difference between them.

\subsection{Continuous sources with stochastic successors}\label{sec:continuous}
Now use a two-stage process. At a source with $X$ uniform on $[1,2]$, the evaluation action pays $X$ and leads to one of sixteen labels. Eight labels share multiplier $c_0=1/2$ and eight share $c_1=5/2$. Conditional on $X=x$, the second group has probability $q(x)=.35+.4(x-1)$, with equal probabilities inside each group. The next state carries the scalar $c_Hx$. At that stage the target continues to a zero-reward terminal state while the behavior resets to a fresh independent source. Both take the evaluation action at the source. The data are exactly the source transitions. Thus this is a restricted off-policy objective with no coverage of the target's continuation action. All source states are distinct almost surely. The example tests residual minimization under distribution shift. Its optimizer does not give the true value function.

Use one shared linear weight $w$ on the scalar state feature, discount $.9$, and write $a=.55$, $d=1.8$, $D=a-dq(X)$, $D_H=a-dH$. The population objective and its excess are
\[
 L(w)=\E X^2(Dw-1)^2,\qquad
 L(w)-L(w_*)=A(w-w_*)^2,\qquad
 A=\E X^2 D^2,\quad w_*=\E[X^2D]/A .
\]
Integrating the polynomials gives $A=.7138133$, $\E X^2 D=-1.2066667$, $w_*=-1.6904513$ and $L(w_*)=.2935221$. Cloning replaces $A$ by $A+d^2\E X^2 q(X)(1-q(X))$. Its limit is $-.4927517$, with excess $1.0239541$.

\smallhead{Why TD diverges.}
For fresh samples take $\eta_j=.02/(1+j/100)^{.7}$, starting from $w_0=0$. The unprojected TD update is
\[
 w_{j+1}=(1-\eta_j X_j^2 D_{H_j})w_j+\eta_j X_j^2 .
\]
Every multiplicative factor is positive. The sum of their logarithms is
$-\E[X^2 D]\sum_j\eta_j+O(1)$ almost surely along partial sums. Indeed the centered first-order increments form a martingale with summable variances and the absolute Taylor remainders sum to a finite bound. The diverging positive term makes the product grow without bound, so even the first positive input diverges after propagation. This proves almost-sure divergence of the actual stochastic recursion.

\smallhead{Logging rules.}
Estimate $A$ by averaging $X^2(a^2-2ad\widehat q+d^2 T)$ and the right side by averaging $X^2(a-d\widetilde q)$. The early bit uses $W=H-B$ and $(\widehat q,T,\widetilde q)=((H+W)/2,HW,H)$. This is exactly the product $(a-dH)(a-dW)$ in the quadratic coefficient. A full-uniform control replaces $B$ by $2U-1$. The grouped late procedure draws a public random order of the two groups without evaluating successor values. It reorients the bit at decoding. Reversing both uniforms when the order reverses couples it exactly to the early procedure on this binary class. A late control on all sixteen labels uses $W$ from Section~\ref{sec:late} applied to the hit indicator. It uses the same three estimates with its own $W$. The minimax-square control uses $(H,T,H)$ from Proposition~\ref{pr:binary}. For two draws we use their mean for both linear terms and their product for $T$. The exact-probability arm uses $q,q^2,q$. We also include a correctly specified regression of $H$ on $1,X-1$, plugging the fitted probability and its square into these equations. This control can pool data across distinct sources.

For all normal equations we minimize the empirical quadratic over $[-5,5]$, checking endpoints for nonpositive curvature. This bounds the cost of a poorly estimated denominator at small sample sizes. The true optimum and the clone limit are interior. By the strong law the estimates with unbiased coefficients converge to the true minimizer, and the correctly specified regression is consistent by the nonsingular design covariance. We report TD unprojected to test its divergence.

\begin{center}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrr@{}}\toprule
Training rule & 512 records & 32,768 records & MC SE at 32,768\\\midrule
Exact probabilities &.000360&.0000052&.0000003\\
Linear probability fit &.01509&.0002076&.0000129\\
Two independent draws &.03848&.0005176&.0000313\\
Early bit or grouped late bit &.29710&.0023347&.0001517\\
Minimax square bit &.18114&.0016682&.0001045\\
Early full uniform &.02849&.0003713&.0000235\\
Late bit, sixteen labels &1.65808&.0166350&.0012126\\
Cloned successor &1.02551&1.024094&.0002314\\
TD(0) &$3.25\cdot10^5$&$1.80\cdot10^{33}$&$1.16\cdot10^{32}$\\\bottomrule
\end{tabular}
\end{center}
\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{continuous.pdf}
\caption{Continuous experiment, 512 paired streams. Left, mean excess MSBE with one Monte Carlo standard error. Right, the same risk on a wider logarithmic scale including unprojected TD and cloning. The early and grouped late bit runs coincide by coupling.}
\end{figure}
Entries are mean excess MSBE over 512 independent streams at nested budgets. At 32,768 records the early bit's excess above two draws averaged $.0018171$ with paired standard error $.0001548$. The grouped and ungrouped late arms differed substantially at both budgets. At 512 records the ungrouped arm hit the constraint on 77 streams, including 34 with nonpositive curvature. The early bit hit it on four streams. Neither hit it at the final budget. The continuous-state test removes exact-state counting but leaves regression competitive when the probability model is known up to a few parameters.

\section{Checks, precedents and scope}
\smallhead{Numerical checks.}
Exact integer integration checked conditional means, unconditional variances and attainment at the four stated constants across 710 design and input combinations for $2\le k\le7$. A separate symbolic expansion checks the triple terms appearing in~\eqref{eq:upperu}. These finite checks complement the proofs. For the full-seed construction, at $k=1024$ the fixed-count refinement of~\eqref{eq:general-lower} gives $90.66$, the bound~\eqref{eq:mix} is $96.76$ and the exact unsplit optimum is $128.12$. Proposition~\ref{pr:finite} in Appendix~\ref{app:finite} gives $95.17$ as the exact worst variance of our specific mixture to two decimal places. The $k=1024$ unrestricted optimum rounds to $90.66$ by Theorem~\ref{th:general}. The $k=70$ crossing of the older tournament--race comparison in Appendix~\ref{app:finite} concerns that benchmark alone. Exact integration also checks the new three-label joint moments. Direct tests of the common decoder used $144,288,576,1152$ trials at $k=4,5,6,7$ respectively. The maximum absolute weighted bias stayed below $1.3\cdot10^{-14}$. Exact rational arithmetic verified the five polynomial certificates twice by different expansions, and the count and tie formulas agreed with numerical enumeration through $m=2000$.

\smallhead{The closest identity already exists.}
The AR estimator in Yin, Yue and Zhou~\cite[Theorem 1]{arsm} gives a universal conditional proxy. For a uniform Dirichlet vector $Z$ and winner $Y=\arg\min_j Z_j/p_j$, apply their logit derivative identity to the test function $\ind_{\{Y=i\}}$. The derivative of $p_i$ is $p_i(\ind_{\{i=j\}}-p_j)$ with respect to logit $j$. Hence
\[
 \E[1-kZ_j\mid Y=i]=\ind_{\{i=j\}}-p_j,\qquad
 W=f_Y-\sum_j f_j(1-kZ_j)
\]
satisfies~\eqref{eq:condition}. Its correction has second moment $\frac{k}{k+1}\sum_j(f_j-\bar f)^2$ by the Dirichlet covariance, where $\bar f$ is the arithmetic mean. Thus conditional estimation from a single full-noise record and a linear-in-$k$ upper bound are prior. Binary AR~\cite{arm} supplies the underlying uniform score. The threshold partition can be viewed as a randomized reduction to this binary identity.

Other related mechanisms include coupled discrete gradient estimators~\cite{dong}, public randomness for inverse categorical sampling~\cite{kudi}, seed-based estimation~\cite{cohen} and one-bit unbiased compression~\cite{ben,jiang}. Conditional fairness is a constraint on the allowed joint experiment. Without the requirement that the side information have a law independent of $p$, a service that knows $p$ can simply return an independent Bernoulli draw of mean $p^\top f$ alongside the token, achieving variance at most $1/4$. That different interface can be more useful. Our results price what can be obtained by disclosing only specified sampling randomness.

\smallhead{Double sampling and indirect measurements.}
Bellman residual minimization and its paired-sample difficulty have an established literature~\cite{baird,maillard}. Dual formulations~\cite{dual,sbeed} and approximate future-noise reuse~\cite{zhu} give other ways to address conditional objectives. Our result retains the literal squared conditional mean and changes the simulator. The batch bound uses a distribution-estimation reduction~\cite{barnes,acharya}. The companion study \emph{One token from each teacher} considers a whole tensor with a specified split budget. Here a single contraction can have dimension-independent error when it is named early. The new statistical issue is the quantifier over future contractions.

\smallhead{Limits.}
These are minimax guarantees for a controlled channel. A negative scalar estimate or a value greater than one is allowed. It cannot in general be interpreted as a new label. The analysis does not establish a benefit at fixed training compute, an improvement on real control tasks, or a guarantee for arbitrary data-dependent reuse of a logged response. The adaptive menu risk between the two bounds in (M3), the separate finite self-mass optimum above three labels, and a cost model charging for the public random settings remain open.

\appendix
\section{Exact risk of the fixed tournament--race sampler}\label{app:finite}
This appendix analyzes a benchmark that assigns the self-mass term to a separate sampling branch. Keep $m=k-1$.
Let $t_i=m^{-1}\sum_{j\ne i} f_j$ and $C_i=\sum_{j\ne i}(f_j-t_i)V_{ij}$. By Lemma~\ref{lem:tour},
\[
 \E[C_i\mid Y=i]=\sum_{j\ne i}p_j(f_j-t_i),\qquad
 \E[C_i^2\mid Y=i]\le m t_i(1-t_i)/3+5/3.
\]
For the latter inequality, sum the within-group second moments using $\sum_{j\ne i}(f_j-t_i)^2\le m t_i(1-t_i)$. The extra diagonal contribution is at most $2/3$. The between-group part is bounded by the square of the sum of the absolute group means, at most one.

It remains to estimate $(t_i-f_i)(1-p_i)$. A second branch draws iid unit exponentials $E_j$ and returns the minimizer of $E_j/p_j$, ignoring zero masses. This also has law $p$. By the competing exponential calculation, given winner $i$, $E_i$ is distributed as $p_i$ times a unit exponential. Thus $1-E_i$ has conditional mean $1-p_i$ and conditional second moment $1-2p_i+2p_i^2\le1$.

Choose the race with public probability $\alpha$ and the tournament otherwise. With $i=Y$ report
\[
 W=f_i+\begin{cases}
       C_i/(1-\alpha),&\text{tournament},\\
       (t_i-f_i)(1-E_i)/\alpha,&\text{race}.
       \end{cases}
\]
The branch probabilities given $Y=i$ remain unchanged. The means add to $m_p$, and the conditional second moment of the correction is bounded by
\begin{equation}\label{eq:mix}
 \max_{0\le t\le1}\left\{
 \frac{m t(1-t)/3+5/3}{1-\alpha}
 +\frac{\max(t^2,(1-t)^2)}{\alpha}
 \right\}.
\end{equation}
Take $\alpha=\min(1/2,\sqrt{3/m})$. Put $t=1/2\pm z$. The terms depending on $z$ are $z/\alpha-[m/(3(1-\alpha))-1/\alpha]z^2$, whose maximum is $O(1)$ for large $m$. The remaining terms yield the bound $k/12+\sqrt k/(2\sqrt3)+O(1)$. The simple bound overpays for the common direction. The exact analysis below concerns this specific decoder only. Computing all edge uniforms eagerly requires quadratic space, although a linear number suffices for the actual matches and the winning row.

The upper bound in~\eqref{eq:mix} sacrifices constants for simplicity. Here we compare the actual construction with the optimal one-interval design. Keep $m=k-1$, $\alpha=\min(1/2,\sqrt{3/m})$, $\beta=1-\alpha$ and $\lambda=2\beta/\alpha$. Write
\[
 g(t)=\frac m3t(1-t)+\frac\lambda2t^2,\qquad
 D_n=\frac23(1-3/n+2/n^2)-\lambda(n-1)/n^2.
\]

\begin{proposition}\label{pr:finite}
For every fixed binary tree, the worst unconditional variance of the displayed tournament--race decoder is
\[
 \frac1\beta\max_{1\le l\le m}\Big\{g(l/m)+(l/m)^2\max(0,D_{k-l})\Big\}.
\]
An attaining query has $l$ ones. Its distribution is supported on the zeros, either a point mass or uniform on all zeros. This variance is strictly below $C_k/3$ exactly when $k\ge70$.
\end{proposition}

\begin{proof}
Variance is convex in $f$ because the decoder is linear. Take a binary query. Constants have zero variance. Call its smaller class $A$ with $n$ labels and probability $w$, and its other class $B$. Put $t=(k-n)/m$, $v=n/m$, $u=t-v\ge0$. Thus $t+v=1+1/m$. Write $r_i=t$ on $A$ and $r_i=v$ on $B$, $h_{ij}=f_j-t_i$ with $t_i$ the earlier leave-one-out mean, and $x_{ij}$ for the fraction of the two child masses on $i$'s side at the first node joining $i,j$. Terms with zero probability factors vanish. From Lemma~\ref{lem:tour} and its proof, using $\Var W=\E(W-f_Y)^2-\Var_p f_Y$ and $\sum_{j\ne i}h_{ij}^2=m r_i(1-r_i)$, we have
\[
\begin{aligned}
 \beta\Var W={}&\sum_i p_i g(r_i)-\lambda\sum_i r_i^2p_i^2(1-p_i)-\beta w(1-w)\\
 &+\tfrac23\sum_{i\ne j}p_i p_j(1-2x_{ij})h_{ij}^2
  +2\sum_i p_i\!\!\!\sum_{\substack{j<h\\\text{different groups at }i}}\!\!\!p_jp_h h_{ij}h_{ih}.
\end{aligned}
\]
Groups here are the sibling subtrees on $i$'s path. Since $x_{ji}=1-x_{ij}$, the ordered pairs within one class cancel. The mixed difference of squares has magnitude $(1-v)^2-(1-t)^2=u(1-1/m)$. The pair term is thus at most $2uw(1-w)/3$.

In any triple, exactly the two leaves that first meet each other contribute as central labels. A triple entirely in $A$ contributes $4t^2$ times the product of its masses, and in $B$ the coefficient is $4v^2$. For two in $A$ and one in $B$, the sum of the two coefficient products before the factor of two is $-2t(1-t)$ or $(1-v)^2-t(1-t)=tu-t/m+1/m^2\le tu$. For two in $B$ it is at most zero by interchange. Twice the sum of mixed mass products is at most $w^2(1-w)+w(1-w)^2=w(1-w)$.

For a normalized law $q$ within $A$, let $S_j=\sum_i q_i^j$ and put
\[
 F_q(w)=[\tfrac23(1-3S_2+2S_3)+\lambda S_3]w^3-\lambda S_2 w^2 .
\]
Use primes for $B$ and arbitrary normalized laws on an empty-probability class. Counting same-class triples gives the cubic upper bound on $\beta\Var W$
\[
 B(w)=wg(t)+(1-w)g(v)+t^2 F_q(w)+v^2F_{q'}(1-w)+Cw(1-w),
 \quad C=(2/3+t)u-\beta.
\]
It is exact at both endpoints. In its degree-three Bernstein expansion the interior coefficients are
\[
 \frac{g(t)+2g(v)+C-\lambda v^2 S'_2}3,\qquad
 \frac{2g(t)+g(v)+C-\lambda t^2 S_2}3.
\]
Both are at most the achievable point-mass value $g(t)$. Indeed $\Delta=g(t)-g(v)=u[\lambda k/(2m)-1/3]\ge2u/3$, so $C-2\Delta\le u/3-\beta<0$. For $m\ge18$, $\alpha\le\sqrt2-1$ gives $C-\Delta\le(3-1/\alpha)u-\beta\le0$. For $m\le17$, $C-\Delta\le u-1/2$. If $u>1/2$ then $n=(m+1-mu)/2<m/4+1/2\le4.75$, so $\lambda t^2 S_2\ge u^2/2\ge u-1/2$. The Bernstein weights are nonnegative and sum to one. It remains to maximize the endpoints.

At $w=1$, $F_q(1)=2/3-(2+\lambda)S_2+(4/3+\lambda)S_3$. Take a maximizer with minimal support. At fixed sum the contribution of any two positive entries is affine in their product. A nonpositive slope permits merging, while a positive slope forces equality. Thus a maximizer is uniform on some $r\le n$ entries, with value $D_r$. Convexity in $1/r$ reduces this to $r=1$ or $n$. As $D_1=0$, allowing either class gives the claimed formula.

Finally if $m\ge108$ put $x=\sqrt{m/3}\ge6$. Since $D_n\le2/3$, the numerator in the maximum is at most $x^2t-(x^2-x+1/3)t^2$ with $t=l/m$. Its maximum divided by $\beta$ is at most $x^4/[4\beta(x^2-x+1/3)]<3x^2/8=m/8\le C_k/3$, since $\beta(1-1/x+1/(3x^2))\ge25/36>2/3$.

For $2\le k\le108$ the following finite check uses only rationals. For every $l$ test $r\in\{1,k-l\}$, setting $t=l/m$,
\[
 A=mt(1-t)/3+(2/3)t^2(1-3/r+2/r^2),\quad B=t^2(1-2/r+2/r^2).
\]
For $m\le12$ test $2(A+B)<C_k/3$. Otherwise require both $d=C_k/3-Am/(m-3)>0$ and $d^2>3m[A/(m-3)+B/3]^2$ by rationalizing $A/\beta+B/\alpha$. Every candidate passes precisely for $70\le k\le108$ in this range. The archive supplies this integer comparison in \emph{check\_bound.py}. This threshold applies to the stated construction alone.
\end{proof}

\clearpage
\section{A certificate over the whole simplex}\label{app:slack}
This completes the common decoder argument for $k\ge4$. Use the notation of (V3) and condition all tournament path calculations on the tree permutation as well as the winning label. Averaging over the permutation is valid because the probability of any winner is invariant under it.
For a binary query write \(r\) for the opposite fraction \(a/K\) of a class and \(s=(k-a)/K\) for the other class. For the moment calculations strip the factor \(c\) off every coefficient and put \[
 T(r)=Kr(1-r)-zr^2,\qquad A(r)=(2T(r)+z^2 r^2)/3 .
\] Indeed the stripped coefficients in the row sum to \(zr\), and their squared sum is \(T(r)\). Thus \(A(r)\) is their expected squared signed sum under a uniform permutation. If two specified other labels have opposite-status indicators \(u,v\in\{0,1\}\), define \[
 \begin{split}
 D(r;u,v)&=(u-v)^2+\tfrac45[T(r)-(u-r)^2-(v-r)^2]\\
 &\qquad+\tfrac15[zr-(u-r)-(v-r)]^2,\qquad
 B(r;u,v)=A(r)-D(r;u,v).
 \end{split}
\] The quantity \(D\) is that squared signed sum conditional on the row label being the middle of the triple. Its uniform priority then has density \(6x(1-x)\), the two forced signs are opposite in fair orientation, and the other signs are conditionally independent with mean \(2x-1\). The conditional second moment of this mean is \(1/5\).

Start from the pure contribution \(\sum_i p_i R_{a_i}\), \(a_i\) the opposite count for \(i\). For distinct labels \(i,j\) of opposite classes let \(r,s\) refer to those labels respectively. The following are corrections to the pure contribution.

\begin{itemize}
\setlength{\itemsep}{1pt}\setlength{\parskip}{2pt}
\item
  In the interval branch, integrating the square on label \(i\)'s interval gives the factor \(p_i[g(p_i)-4\ell_i r_i']\) with left and right outside masses \(\ell_i,r_i'\), \(g(x)=1-2x+4x^2/3\). Compared with \(1/3\), \(g(x)-1/3=2(1-x)(1-2x)/3\). Expanding \(1-p_i=\sum_{j\ne i}p_j\) and \(1-2p_i=\sum_{j\ne i}p_j-p_i\) yields for each pair \[
   D_{\rm pair}(r,s)\,p_i p_j(p_j-p_i),\qquad
   D_{\rm pair}(r,s)=\tfrac23 c^2\lambda[A(r)-A(s)] .
  \] Same-class pairs give zero. On each unordered triple, the \(g\) terms give \(4c^2\lambda/3\) times the sum of the three \(A\)'s, while the outside product gives minus the same prefactor times the sum of the three \(D\)'s by the middle event of probability \(1/3\). The resulting coefficient of the triple mass is \(4c^2\lambda/3\) times the sum of the corresponding \(B\)'s.
\item
  For a fixed tree, conditional on \(Y=i\), the second moment of \(V_{ij}\) is \(1/3+(2/3)p_j(1-2x_{ij})\) with \(x_{ij}\) the fraction of mass on \(i\)'s side at the meeting node of \(i,j\). This follows by conditioning on the identity of the opposing winner and the successful match branch, as in the tournament lemma. The within-group distinct mixed moments vanish because only one edge is used, and distinct sibling groups along the path remain independent after conditioning on the wins of \(i\). Since \(x_{ji}=1-x_{ij}\), the same-class diagonal changes cancel pairwise. For opposite classes their aggregated contribution is bounded above by \(C(r,s)p_i p_j\), with \[
   C(r,s)=\tfrac23 c^2 b\left|(1-r)^2-(1-s)^2\right|.
  \] For a fixed triple, exactly two row labels separate the other labels into distinct sibling groups. Each is one of those two with probability \(2/3\) under the randomized leaf labeling. Thus its mixed contribution is \(4c^2 b/3\) times the sum over the three centers of the products of their two stripped coefficients, times the product of the three masses.
\item
  The subtracted \(\operatorname{Var}_p f_Y\) contributes \(-p_i p_j\) for every unordered opposite pair.
\end{itemize}

Combining these terms gives the following coefficients for the distinct-label triple masses \textbf{before} adding the pair terms of degree two. For three in one class it is \[
 E_0(r)=4c^2[b r^2+\lambda B(r;0,0)].
\] For two in the first class and one in the second it is \[
 E_1(r,s)=\tfrac43 c^2\{b[-2r(1-r)+(1-s)^2]
      +\lambda[2B(r;0,1)+B(s;1,1)]\}.
\]
\subsection{Five quadratics}
Let \(L(r)=c((Kr-K/2)^2-1/4)/(3K)\). Then \(R_k-R_a\ge L(r)\), and separately \(R_k-R_a\ge0\). To compare the cubic bound to \(R_k\), multiply the pure slack terms by \((\sum_i p_i)^2\) and the degree-two pair terms by \(\sum_i p_i\). Repeated-index monomials within a single class cost nothing beyond pure slack. For other monomials it suffices to verify the following inequalities. \[
 \begin{array}{ll}
 6L(r)-E_0(r)\ge0 &\text{three distinct, same class},\\
 1+2L(r)+L(s)-C(r,s)+D_{\rm pair}(r,s)\ge0
     &\text{opposite pair with }p_i^2p_j,\\
 2+4L(r)+2L(s)-2C(r,s)-E_1(r,s)\ge0
     &\text{three distinct, two in first class}.
 \end{array}
 \tag{V4}
\] These include the opposite orientations by interchanging the roles of the two classes. For the pair case the sign of \(D_{\rm pair}\) follows from \(p_i p_j(p_j-p_i)\). This is why a bound on the absolute difference of the two \(A\)'s is unnecessary.

Here is a polynomial certificate over the entire real interval containing the optimizer. The accompanying \textbf{certificate.py} performs these operations over exact rationals. Set \(d=m-z^2,\ K=z^2+z+d,\ r=1/2+x/K,\ s=1-(z-1)/K-r\). For the two expressions involving absolute values test both possible signs of the difference. For each of the resulting five expressions multiply by \(90 z^2 K^2>0\). The result is a polynomial \(a_2 x^2+a_1 x+a_0\) with rational coefficients depending on \(z,d\). For each of \(P=a_2\) and \(P=4a_2a_0-a_1^2\), let \(e=\deg_d P\). Expand \[
 (v+1)^e P(2+u,(2v-3)/(v+1)).
\] Every coefficient is nonnegative, and the constant term is positive. The table gives the smallest nonzero coefficients for the two polynomials.
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{lrr}\toprule
Expression & Leading coefficient test & Negative discriminant test\\
\midrule
Same class & 180 & 69,984\\
Pair, either sign & 90 & 32,400\\
Mixed triple, either sign & 180 & 171,936\\
\bottomrule\end{tabular}\end{center}
This proves (V4) for all real \(x\), \(z\ge2\), \(-3\le d<2\), and at \(d=2\) by continuity. The optimum is within this range by the optimizer bounds above. Consequently the full-simplex variance never exceeds its pure-input maximum, as required in Theorem 2.
\smallhead{Independent check.}
A second expansion in the supplement writes the scaled row coefficients as $K\mathbf1_{\rm opposite}-h$ for $h=a$ or $k-a$. Set $z=2+u$, $K=z^2+z-3+w$ and $a=K/2+3(z-1)y/2$. For each slack the supplied exact implementation groups the coefficients of powers of $u,w$ into quadratics $Ay^2+By+C$. All 87 nonzero quadratics obey $2\min(A,C)\ge |B|$, enough by $2|y|\le1+y^2$. This independent test needs only $m\ge z^2-3$ and $z\ge2$.

\section{A separate self-mass experiment}\label{app:self}
Consider separately a seed \(\omega\) and a categorical sampler. A fixed set of scores \(S_i(\omega)\) is required to satisfy \[
 E[S_i\mid Y=i]=1-p_i
\] for every \(p_i>0\). At the pure input \(e_i\), \(E S_i=0\) and the second moment \(v_i=E S_i^2\) is the pure-state variance. These scores are more restricted than the full decoder in (V3), whose correction can be split across all query directions.

On the binary face with probabilities \(x,1-x\) on \(i,j\), denote by \(A_x\) the event of output \(i\). Then \[
 E[\mathbf1_{A_x}S_i]=x(1-x),\qquad
 E[\mathbf1_{A_x}S_j]=-x(1-x).
\] The second follows by complement and the centered pure-input identity. It holds for each fixed \(x\). For \(D=(S_i-S_j)/2\), and also for \(D=S_i\), this implies \[
 E(D-t)_+\ \ge\ \sup_{x\in[0,1]}x(1-x-t)
 = E(U-t)_+,\quad U\sim\mathrm{Unif}[-1,1].
 \tag{S3}
\] Thus \(D\) dominates a centered uniform in convex order. This characterization follows by representing any piecewise-linear convex function as an affine function plus a nonnegative combination of hinges and then approximating a convex function from below. In particular \(ED^2\ge1/3\). Equality forces the law of \(D\) to be uniform, since the nonnegative continuous difference of the two hinge curves has integral zero by the second moment identity and centering.

If \(v_i=1/3\), the event of probability \(x\) with integral \(x(1-x)\) of a uniform \(S_i\) must be its upper tail \(\{S_i\ge1-2x\}\) up to null events. Indeed the same-mass tail uniquely maximizes the integral, by comparing the signs of \(S_i-(1-2x)\) on the symmetric difference. This argument also applies to \textbf{any} input with \(p_i=x\). Consequently simultaneous equality at every pure point requires the corresponding uniform thresholds to partition at every fixed input up to separate null sets. Already the three binary equal-mass faces on a triple would force three events of probability half to be pairwise complements, an impossibility. Those three tests concern events at one threshold. A claim of literal equality between full random variables, such as \(U_i=1-U_j\), would require the binary faces at all rational thresholds as well. See also Lauzier, Lin and Wang~\cite{counter} on pairwise countermonotonicity.
\subsection{Pure-state lower bounds}
Equation (S3) for differences gives \(E(S_i-S_j)^2\ge4/3\). Since the sum over unordered pairs equals \(k\sum_i E S_i^2-E(\sum_i S_i)^2\), one obtains \[
 \max_i v_i\ge\frac{2(k-1)}{3k}.
 \tag{S4}
\] In particular the exact pure-point optimum at \(k=3\) is \(4/9\), since \(S_i=2X_i\) in (T1)--(T2) attains (S4). For \(k=2\) the binary uniform construction attains \(1/3\).

A stronger bound at large \(k\) follows by using only the midpoint conditions. They imply \(E|S_i-S_j|\ge1\) for every pair, by (S3) at \(t=0\) and centering. Sort the scores pointwise as \(S_{(h)}\). The sum of absolute pair differences equals \(\sum_h(2h-k-1) S_{(h)}\). Cauchy--Schwarz and \(\sum_h(2h-k-1)^2=k(k^2-1)/3\) imply \[
 \max_i v_i\ge\frac{3(k-1)}{4(k+1)} .
 \tag{S5}
\] This tends to \(3/4\) and is stronger than (S4) for \(k>8\).

For \(k\ge6\), a further check that (S4) cannot be tight uses characteristic functions. For \(\theta>0\), the function \(x\mapsto\theta^2 x^2/2-\cos(\theta x)\) is convex. By (S3), \[
 E\cos(\theta D)\le \frac{\sin\theta}{\theta}+
 \frac{\theta^2}{2}(E D^2-1/3).
\] Averaging over distinct pairs uses \(E|\sum_i \exp(\mathrm i\theta S_i/2)|^2\ge0\), giving an average cosine at least \(-1/(k-1)\). Combining with the pair-of-squares identity yields \[
 \max_i v_i \ \ge\ \frac{2(k-1)}k
 \left[\frac13+\frac2{\theta^2}
       \left(-\frac1{k-1}-\frac{\sin\theta}{\theta}\right)_+\right]
\] whenever \(\theta=3\pi/2\), or more generally by combining with (S4) at any \(\theta>0\). The improvement at \(3\pi/2\) is strict for all \(k\ge6\).
The uniform Dirichlet race of Yin, Yue and Zhou gives \(S_i=1-kZ_i\) on output \(i\), with pure variance \((k-1)/(k+1)\) by the beta marginal. For any \(p\), let independent unit exponentials be \(E_j\), \(Z_j=E_j/\sum_h E_h\). The winner depends only on \(Z\). The sum is independent of \(Z\) with second moment \(k(k+1)\), and \(E_i\mid Y=i\) is \(p_i\) times a unit exponential. Therefore \[
 E[(1-k Z_i)^2\mid Y=i]
   =1-2p_i+\frac{2k}{k+1}p_i^2 .
\] The second moment tends to one when \(p_i\downarrow0\). At a diffuse law the mean alone forces \(E[S_Y^2]\ge(1-1/k)^2\), whatever the pure-point score variance. Thus changing the pure-state variance in the old uniform bound (13) is invalid. In the two-branch formula, a balanced binary query and a nearly uniform population supported entirely on one value class already have \(1-p_i\to1\) for every reported label. The self-mass contribution then retains its leading second moment.
\subsection{A matching asymptotic result}
Let \(J_k\) be the infimum of \(\max_i E S_i^2\) over public-seed categorical samplers and scores \(S_i\) computed only from the seed and the observed label, subject to \(E[S_i\mid Y=i]=1-p_i\) for every law \(p\) with \(p_i>0\). The sampling function can use \(p\). All seed variables are independent of \(p\). The criterion measures variance on pure inputs. It does not control variance uniformly over non-pure laws.

For \(k\ge2\), writing \(g=3/[2(k+1)]\), the bounds are \[
 \frac{3(k-1)}{4(k+1)}+\frac{k-1}{2k}g^4\le J_k\le\frac34 .
\] In particular \(J_k=3/4+O(1/k)\). Combine with the preceding inequalities for the sharper small-alphabet and trigonometric bounds and with the Dirichlet race upper \((k-1)/(k+1)\). The exact answer for finite \(k\ge4\) is left open.
Use the hinge bound (S3) above. Order the seed scores increasingly, let \(a_h=2h-k-1\), and set \(T_h=g a_h\). Denote \(\bar v=k^{-1}\sum_i E S_i^2\) and \(v_0=3(k-1)/(4(k+1))\). We have \[
 \sum_h a_h E S_{(h)}\ge k(k-1)/2=\sum_h a_h T_h,\qquad
 \sum_h T_h^2=kv_0 .
\] Indeed the left side is the expected sum of unordered pair gaps, each at least one by the hinge inequality. Completing the square gives \(\sum_h E(S_{(h)}-T_h)^2\le k(\bar v-v_0)\).

Independently take two uniform distinct ranks \(h,l\) in random order. Let \(D=(S_{(h)}-S_{(l)})/2\) and \(D_0=(T_h-T_l)/2\). Unconditionally \(D\) has the same law as a half-difference on a uniformly drawn distinct ordered pair of labels. Thus \(D\) dominates a centered uniform on \([-1,1]\) in convex order. We have \(E|D_0|=1/2\), \(|D_0|\ge g\), and \[
 E(D-D_0)^2\le k(\bar v-v_0)/(2(k-1))
\] by the pair sum of squared differences. The function \((|x|-g)_+\) is convex and 1-Lipschitz. Its expectation at \(D\) is at least \((1-g)^2/2\), and at \(D_0\) is \(1/2-g\). Cauchy--Schwarz forces \(E(D-D_0)^2\ge g^4/4\), proving the claimed lower bound.
\subsection{A binary merge that regenerates a uniform score}
Start with independent public \(S_i\sim\mathrm{Unif}[-3/2,3/2]\). First ignore the signs used for final calibration. Combine winners recursively up any binary tree. Each incoming child carries a score uniform on this interval and independent of its winner identity. The subtrees are independent for each fixed \(p\). Empty children always lose, giving a bye to a nonempty child, preserving its score. Ignore all-empty subtrees.

Suppose the two positive child mass fractions are \(t\le1/2\) and \(1-t\), resolving a tie deterministically. Write their incoming scores as \(3(u-1/2),3(v-1/2)\) with independent uniform \(u,v\in[0,1]\). Put \(w=\sqrt{2t}\). The smaller child wins iff \(u-v>1-w\). This triangle has probability \(t\). The conditional winning coordinate density of \(u\) is \((u-1+w)_+/t\), and that of \(v\) on the other branch is \([1-(w-v)_+]/(1-t)\). The winning incoming score conditional means are \[
 \mu_t=3/2-w,\qquad \mu_{1-t}=t\mu_t/(1-t).
\] The first follows from the triangle's centroid, and the second by the zero mean of the incoming common score and its conditional mean \(-\mu_t\) on a smaller-child win. Both satisfy \(\mu_s\ge1-s\) by \(\mu_t-(1-t)=(1-w)^2/2\).

\textbf{Regeneration.} For either winning branch of share \(s\), write \(Q_s\) for the quantile of the winning incoming score on that branch. Its density on its support is nondecreasing, so \(Q_s\) is continuous and concave, with \(Q_s(1)=3/2\). Put \(A_s(x)=\mu_s+3s(x-1/2)\) and \(\phi=Q_s-A_s\). Their integrated means agree, so \(\int\phi=0\). Moreover \[
 \phi(1)=
 \begin{cases}
 w-3t/2 & s=t,\\
 t(w-3t/2)/(1-t) & s=1-t ,
 \end{cases}
\] both nonnegative. By concavity all strictly negative values lie below all strictly positive ones in the quantile parameter.

We give an explicit quantile coupling, a single-crossing version of Jourdain and Margheriti's family~\cite{couple}. Let \(M=\int\phi_+=\int\phi_-\). For \(M>0\) set the symmetric off-diagonal kernel density on \(\phi(x)<0<\phi(y)\) to \[
 K(x,y)=K(y,x)=
 \frac{[-\phi(x)]\phi(y)}{M[Q_s(y)-Q_s(x)]},
\] and zero elsewhere. The denominator is at least \(M(\phi(y)-\phi(x))\) since \(A_s\) is increasing. Consequently each row integral is at most one. Put the remaining probability on the diagonal, or use the identity kernel if \(M=0\).

Convert the incoming score to its quantile level \(x\) using its branch-conditional CDF. Given \(x\) draw \(y\) from that completed kernel using fresh independent seed randomness. The level \(y\) is uniform by symmetry. The same kernel gives the reverse conditional law, hence \[
 E[Q_s(x)\mid y]=Q_s(y)-\phi(y)=A_s(y).
\] Indeed integrating the change \(Q_s(x)-Q_s(y)\) cancels the kernel denominator, leaving the integral of the opposite-sign part of \(\phi\) divided by \(M\). The outgoing score \(Z=3(y-1/2)\) is therefore uniform independently of the winner identity, with \[
 E[\text{winning incoming score}\mid Z,\text{winning branch of share }s]=\mu_s+sZ.
\] Continuity of quantiles, measurable integration and sampling by a generalized inverse give a measurable function of the child masses and fresh uniform coins. No computational efficiency of this integral kernel is assumed.
\subsection{Exact calibration}
A nonempty subtree of total mass \(P\) returns winner \(i\) with probability \(r_i=p_i/P\). Its outgoing uniform score is independent of that identity. For positive \(p_i\) maintain the additional invariant \[
 E[\text{initial leaf score at }i\mid \text{winner }i,Z]
     =a_i+r_i Z,\qquad a_i\ge1-r_i,
\] where \(a_i\) is deterministic given the masses and tree. At a leaf \(a_i=0\). At a merge with child share \(s\), future calculations only use the child's winner and score and independent randomness. By regeneration the new coefficients are \(a_i+r_i\mu_s\) and \(r_i s\), satisfying the claimed bound. A bye leaves them unchanged. At the root the initial leaf score conditional on output \(i\) has mean \(a_i\ge1-p_i\).

For exactness retain the \textbf{original} public \(S_i\) as the decoder scores. Before sampling, multiply each initial leaf score by an independent random sign \(\sigma_i\) with mean \((1-p_i)/a_i\), using fresh uniform coins and the precomputed root coefficients. Use sign \(+1\) if \(p_i=0\) or \(a_i=0\), the latter implying \(p_i=1\) on a positive leaf. The flipped scores are independent of the entire sign vector for each fixed \(p\) by symmetry. The subsequent winner uses only flipped scores, masses and fresh coins. It retains its categorical law. Thus on every positive-probability output \[
 E[S_i\mid Y=i]=E[\sigma_i]\,E[\sigma_iS_i\mid Y=i]=1-p_i .
\] The original scores have second moment \(3/4\), proving the upper bound. The signs themselves need no transmission. Their distributions can depend on the law because they are computed by the sampler using independent seed uniforms.

\section{Proof of the structured menu bounds}\label{app:menu}
\subsection{An early randomized query}
Choose a factorization of \(G\) with arbitrary query vectors \(v_f\) and label vectors \(w_j\) of norm at most one. Append independent orthogonal coordinates to make all label norms one without changing their inner products with queries. On each record draw a standard Gaussian vector \(Z\) in this finite-dimensional space. Set \(h_j=\operatorname{sign}\langle Z,w_j\rangle\). This signed query is now known to the designer before observing \(P\). Use a one-interval early sampler with labels of value \(-1\) first and those of value \(+1\) second. With \(U\) the uniform sample and an independent private uniform \(V\), log \(H_{\rm bit}=\mathbf1_{\{V<U\}}\) and the label \(Y\), retaining the public setting \(Z\). Write \(B=2H_{\rm bit}-1\) and \(W=h_Y-2B\).

Within each sign class order labels by an independent uniform permutation, whose within-class signs average to zero. Equivalently a fair reversal of a fixed order within each class suffices. With these coins included in the design, the bit remains conditionally fair. Averaging the within-class order conditionally on \(P,Y\) and \(Z\) gives \(E[W\mid P,Y,Z]=P^\top h\). This follows from \(E[B\mid P,Y=i,\mathrm{order}]=\sum_{j\ne i}S_{ij}P_j\) with \(S_{ij}=1\) if \(j\) precedes \(i\) and \(-1\) otherwise. The identity also holds for constant \(h\) after the random order. Always \(|W|\le3\).

The post hoc vector \[
 X_f=\sqrt{\pi/2}\,\langle v_f,Z\rangle e_Y W
\] has mean \(M G_f\), treating the row as a column on multiplication. Indeed \(E[Z\operatorname{sign}\langle Z,w_j\rangle]=\sqrt{2/\pi}\,w_j\), and the conditional law of \(Y\) given \(P,Z\) is \(P\). Moreover \(E\|X_f\|_2^2\le(9\pi/2)\|v_f\|^2\). Averaging gives risk \(O(\gamma_2(G)^2/n)\). The bit encoder uses no query information or probability-dependent variable except the allowed \(U\). The signs depend on the random setting and the public menu.
\subsection{Estimating the residual in transposed orientation}
For a row \(h\) of \(H\) with \(\|h\|_\infty\le L\), use the independent uniform-permutation design of Section 5. With \(R_i=(\mathrm{rank}(i)-1)/(k-1)\), \(c_k=(k+1)/(12(k-1))\) and the same fair-bit rule, form \[
 T_i=h_Y\left(\mathbf1_{\{Y=i\}}-c_k^{-1}(H_{\rm bit}-1/2)(R_i-1/2)\right).
\] Conditional on \(P,Y=j\), the order is uniform and the bit mean for a given order equals the interval midpoint. For a predecessor event \(\{\ell\text{ before }j\}\) the centered rank product has expectation \(c_k\) at \(i=j\), \(-c_k\) at \(i=\ell\), and zero elsewhere, by conditioning on the rank and symmetry. Summing with weights \(P_\ell\) gives \(c_k(\mathbf1_{\{i=j\}}-P_i)\). Thus \(E T_i=(Mh)_i\), and \(|T_i|\le4L\).

Let \(\mu_i=E P_i\). Clip the empirical mean to \([-L\widehat\mu_i,L\widehat\mu_i]\), where the cap uses the empirical token frequencies from the same samples. With the true cap each coordinate's expected error squared is at most \(L^2\min(4\mu_i^2,16/n)\) since \(|(Mh)_i|\le L\mu_i\). Changing the cap moves it by at most \(L|\widehat\mu_i-\mu_i|\), with summed expected squared effect at most \(L^2/n\). The summed risk is \(O(L^2\min(k/n,n^{-1/2}))\) by \(\sum_i\mu_i=1\). For the \(k/n\) bound one may omit clipping. Divide the records into two fixed halves for the two constructions, add their requested vectors and use the squared triangle inequality. When \(n=1\) output zero, since \(\|F\|_{\max}^2\le2\mathcal G_1(F)^2\). This proves the upper bound in (M2).

For \(a=k\), \(\gamma_2(H)\le\sqrt{k}\|H\|_{\max}\) by the coordinate basis. The triangle inequality for \(\gamma_2\) follows by rescaled direct sums. Thus \(\gamma_2(F)/\sqrt2\le\mathcal G_k(F)\le\gamma_2(F)\). This proves the large-sample simplification.
\subsection{One rectangular family for both lower bounds}
Both lower bounds use distinct row labels \(i\in I\) and column labels \(j\in J\), with \(r=|I|,s=|J|\). Let \(q\) be a probability law on \(J\). Assign base population weights \(q_j/(2r)\) to the midpoint atoms \((e_i+e_j)/2\), \(1/(4r)\) to each row vertex and \(q_j/4\) to each column vertex. A perturbation \(h_{ij}\) changes the midpoint weight by \(h_{ij}\) and each of its two endpoint vertex weights by \(-h_{ij}/2\), summed over incident edges. If \(|h_{ij}|\le q_j/(4r)\), all weights are nonnegative, total mass is one and each vertex retains at least half its base weight. All perturbations preserve the ordinary token marginal.

Each perturbation changes the target row coordinate by \[
 (Mf)_i-(M_0 f)_i
     =\tfrac14\sum_{j\in J} h_{ij}(f_j-f_i).
 \tag{M4}
\] For a fixed seed and public design, each midpoint must return one of its own endpoints and each vertex itself, simultaneously up to a common null set since the atom set is finite. Hence the change in output probability due to a single \(h_{ij}\) is exactly \(h_{ij} Z_{ij}\) at the row endpoint and its negative at the column endpoint, with \(Z_{ij}=\mathbf1_{\{\text{midpoint returns row}\}}-1/2\). Unused labels never occur. This finite description remains valid for adaptive designs, taken conditionally on each past, with the same kernel at a fixed history across parameter values.

There is also a universal baseline \[
 R_{\rm ad}(F,n)\ge c\|F\|_{\max}^2/n . \tag{M5}
\] Select a query and coordinate attaining the maximum, and mix its vertex with another vertex at weights \(1/2\pm c'/\sqrt n\). Even observing the vertex itself on every record is just the Bernoulli mean problem. The target coordinate changes by the weight difference times that entry. The two-point bound follows by the elementary chi-squared or KL comparison.
\subsection{A common ellipsoid for preassigned policies}
Fix a preassigned logger and its decoders with worst risk \(R_*\), and fix the disjoint sets \(I,J\). Write \(Z_i\) for the row vector of midpoint signs from the rectangular family. Define \[
 A=\frac1{nr}\sum_{t=1}^n\sum_{i\in I} E[Z_{ti}Z_{ti}^\top].
\] It is PSD, with diagonal \(1/4\). Crucially it depends on neither the population nor the requested index. It is computed over the design and seed randomness, with all preassigned coins conditionable in advance. This independence would fail for a policy that uses the observations to change later designs.

Take any real vector \(\xi\) on \(J\) of \(\ell_1\) norm one, choose \(q_j=|\xi_j|\), and independently sample fair signs \(x_i\). In the rectangular family set \(h_{ij}=\delta x_i \xi_j/(4r)\), \(0<\delta\le1\). The adversarial population is allowed to depend on the policy, but the policy does not see the population when assigning its designs. A coordinate \(q_j=0\) can be omitted. For a single sign flip at \(i\), the row probability moves by \(\delta |Z_i^\top\xi|/(2r)\) in absolute value and column \(j\) moves by \(\delta|\xi_j Z_{ij}|/(2r)\). Other rows are unchanged. Conditional on the tape the denominator probabilities are at least \(1/(8r)\) and \(q_j/8\) respectively, due to the vertices. By chi-squared comparison and averaging the chain rule over signs and rows, the mean neighboring transcript KL is at most \[
 C n\delta^2 r^{-1}\{\xi^\top A\xi+1/r\}.
 \tag{M6}
\] This includes the full independent seed. The column cost uses \(\sum_{j:q_j>0}\xi_j^2/q_j=1\). No requirement that the query be random is used.

Assume \(r\le\sqrt n\) and take \(\delta^2=c_0 r/[n(\xi^\top A\xi+1/r)]\) with small absolute \(c_0\). This is at most one and (M6) is sufficiently small for averaged Pinsker and binary testing to force a constant fraction of the \(x_i\)'s to be misclassified. Let \(L=\|F\|_{\max}\), \(v=\sum_{j\in J} \xi_j\). If \(|\langle f_J,\xi\rangle|>2L|v|\), equation (M4) gives a row signal of absolute value at least \(\delta|\langle f_J,\xi\rangle|/(32r)\) about its known base mean, times \(x_i\) with known orientation. Decoding by proximity yields \[
 |\langle f_J,\xi\rangle|^2\le C nR_*(\xi^\top A\xi+1/r).
\] If this condition fails, (M5) bounds the left side by \(C nR_* v^2\). Combining and rescaling to arbitrary \(\xi\) gives, with \(B=(A+\mathbf1\mathbf1^\top)/2\) of diagonal at most one, \[
 |\langle f_J,\xi\rangle|
 \le C\sqrt{nR_*}
    \big(\|B^{1/2}\xi\|_2+r^{-1/2}\|\xi\|_1\big)
 \quad\text{for every } f,\xi .
 \tag{M7}
\] The right side is a support function of the sum of an ellipsoid and a cube. Finite-dimensional separation implies that \(f_J=B^{1/2}u_f+v_f\), with \(\|u_f\|_2\le C\sqrt{nR_*}\) and \(\|v_f\|_\infty\le C\sqrt{nR_*/r}\). Use the columns of \(B^{1/2}\) as label vectors. This exhibits a \textbf{single} common factorization for the menu on \(J\), up to the bounded residual.

Split all \(k\) labels into two halves of sizes differing by at most one. For each half \(J\), choose \(r=\min(\lfloor k/2\rfloor,\lfloor\sqrt n\rfloor)\) row labels from the other half and repeat. Combine the two factorizations in orthogonal coordinate spaces. The query norm grows by at most \(\sqrt2\), and the residual entry norm takes the maximum. Since \(r\asymp\min(k,\sqrt n)\), (M7) proves the reverse inequality in (M2).
\subsection{Adaptive designs and integration by parts}
Choose any active set \(S\) of size \(2\le l\le\min(k,\lfloor n^{1/3}\rfloor)\) and split it into two comparable halves \(I,J\). Use the family above with \(q_j=1/s\) and \(h_{ij}=\theta_{ij}/(4rs)\). The independent parameters have a smooth prior on \([-1,1]\) with density \(\cos^2(\pi x/2)\). It integrates to one, vanishes at both endpoints, and has score second moment \(\pi^2\). Let \(S_{ij}\) denote the score, with respect to \(\theta_{ij}\), of the joint prior and public transcript density, using the full independent design and sampler seeds. Scores and expectation below use the same joint probability space across every queried decoder.

Conditional on each common history and current tape realization, the derivative of the next output probabilities has support on the two endpoints only, with absolute size at most \(1/(8rs)\). Their probability lower bounds are \(1/(8r),1/(8s)\). Thus each step has conditional score second moment at most \(C(r+s)/(r^2s^2)\) and conditional mean zero. The cross terms vanish by iterated expectation, including those against the prior score. Hence \[
 E S_{ij}^2\le \pi^2+C n(r+s)/(r^2s^2).
 \tag{M8}
\] These differentiations concern the population weights at fixed histories and coins. The sampling maps need not be smooth in the teacher and the policy need not be differentiable. Given the public tape, the transcript probability for a fixed label history is a product of positive affine expressions in the parameters, each computed by evaluating the policy at that history. The common positive vertex floors and the finite alphabet justify differentiation and integration. One may clip each decoded coordinate into \([0,1]\), so all decoded values used below are bounded.

Write \(e_i(f)=\widehat y_i(f)-(Mf)_i\) for the error of the decoded row. Integration by parts with the zero prior boundary, using (M4), gives \[
 E[e_i(f) S_{ij}]= E[\partial_{\theta_{ij}}(Mf)_i]
   =(f_j-f_i)/(16rs).
 \tag{M9}
\] Use the Hilbert space of \(r\)-tuples of square-integrable functions on the joint probability space. The query vector \((e_i(f))_i\) has norm at most \(\sqrt{R_*}\). The column vector \(16s(S_{ij})_i\) has squared norm at most \[
 C\{ r s^2+n(r+s)/r\}\le C'n,
\] because \(r,s\) are comparable and \(l^3\le n\). Their inner product by (M9) is \(f_j-r^{-1}\sum_{i\in I} f_i\). This factors the centered query matrix on \(J\) at cost \(C\sqrt{nR_*}\). Add back the row constant using one more scalar coordinate and the baseline (M5). Interchange the halves and take a direct sum to get \(\gamma_2(F_{\cdot,S})\le C\sqrt{nR_*}\). The single-site case follows from (M5). This proves (M3). No simultaneous success event across queries or union bound on the menu is invoked.

\section{Repeated-state control}\label{app:tabular}

We tested a 64-state Markov reward process with eight feature groups of eight states each. Write $c_i=-1$ in the first four groups and $+1$ in the last four. Within each group four states have subtype $z_i=1$ and four have $z_i=-1$. For group index $g_i$, set
\[
 \gamma=.6,\quad r_i=.4(.5+.32c_i+.16 z_i),\qquad
 P_{ij}=.2\,\ind_{\{g_i=g_j\}}/8+.8(1+.8z_i c_j)/64 .
\]
Use one value in $[0,1]$ per group. The primary score is excess $J-J^*$ for $J$ the mean of $J_i$ over sources and $J^*$ its optimum in this class. True value MSE uses the solution of the full Bellman equation. These measure different properties when the class is misspecified.

\smallhead{Protocol.}
Each sweep visits the 64 sources in a new random order. Starting at $.5$, projected stochastic gradient descent uses batches of 32 with step $4/(1+t/64)^{.65}$ at update $t$ from zero. Evaluate the average of the latter half of the iterates. The conditional gradient identity applies at each source. Sampling without replacement does not make each step uniformly distributed over all sources conditional on the history. The experimental sampler uses a fresh uniform tie permutation, a valid alternative to the list reversal. Methods are paired by drawing a common successor and placing the uniform at a common random fraction of that outcome's interval under each order. This is equivalent in law to the forward sampling protocol for each arm. Only the simulation code sees the row probabilities.

Controls include the same transition in both factors (clone), TD(0), true pairs with symmetrized gradients at equal record or transition counts, and an empirical model built from observed successor counts. A within-source U-statistic removes diagonal cross products when there are repeats. The batch normal equations use an eigenvalue floor of $.05$ in group normalization and clip the solution to the unit box. Full details and seedwise scores are in the archive.

\begin{table}[t]
\caption{Mean excess squared Bellman residual objective, in units of $10^{-6}$, over 48 paired seeds. Columns are visits per source for single-transition arms. Smaller is better. Asterisks mark follow-up tests.}\label{tab:rl}
\centering\small\medskip
\begin{tabular}{@{}lrrrr@{}}\toprule
Method&1&8&64&512\\\midrule
Early bit, unit range &13,576&5,697&865&118.54\\
Early full uniform, unit range &4,794&1,771&323&35.74\\
Early bit, current range &666&608&74.06&8.03\\
Early full uniform, current range &584&139&23.82&2.28\\
Late bit, rank baseline &4,870&16,469&4,292&645.34\\
Late bit, 64 outcomes$^*$ &3,245&14,080&3,087&225.52\\
Late bit, 8 blocks$^*$ &775&1,012&165&13.75\\
Late full uniform, 8 blocks$^*$ &586&189&36.38&4.18\\\midrule
Clone &633&181&136.93&132.58\\
TD(0)&76&1,213&1,154&1,144.45\\
Pairs, equal transitions&1,428&82&14.70&1.59\\
Pairs, equal source records&451&47&8.73&.80\\
Empirical transition model&314&45&6.53&.76\\
Within-source U-statistic &---&48&6.63&.76\\\bottomrule
\end{tabular}
\end{table}

\smallhead{Results.}
At 512 visits the early current-range bit improved on cloning on all 48 seeds by a mean $124.55$ in table units (paired SE $.88$). It lost to the empirical model on all 48, and to equal-transition pairs on 45. At one visit it lost in mean to TD and the empirical model. Only the first column has a single visit per source for the unpaired methods. True pairs always need a second independent draw at a selected source. These comparisons include the cost of transitions but exclude the computation or transmission of the value partition.

The initial late-query control used a covariance correction with rank $R_j$ normalized to $[0,1]$,
\[
 W=f_Y-\frac{H-1/2}{(k+1)/(12(k-1))}
               \sum_j (R_j-1/2)f_j .
\]
It follows from~\eqref{eq:sign} by taking rank covariances under uniform permutation. In a follow-up we used the optimal late decoders of Section~\ref{sec:late}. Because all queries are constant on the eight known groups, we can choose a uniform permutation of whole groups, preserve the individual token law by ordering states within groups, and decode on the group alphabet. This uses no current parameter values at collection. At 512 visits this reduced mean late-bit excess from $225.52$ to $13.75$ in table units. A batch fit using the symmetric part of the resulting normal equations gave $11.48$ for the grouped bit. These are exploratory comparisons with a shared optimization schedule. Worst-case optimality of a scalar proxy does not imply optimal learning curves.

The restricted residual minimizer has true value MSE $.016858$. TD attained $.014369$ at 512 visits despite larger residual. Improving a squared Bellman residual need not improve the true value approximation under misspecification. In a separate four-outcome check with ties, integrating orders and sampling uniforms gave maximum absolute gradient bias below $6\cdot10^{-17}$ for the original corrected arms and $.0252$ for the clone.

\end{document}